\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{geometry}
\usepackage{amsmath,amssymb,mathtools,bm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{fvextra}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\allowdisplaybreaks
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\e}{\mathbf e}
\newcommand{\nrm}[1]{\left\lVert #1\right\rVert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\nn}{\mathbf n}

\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	citecolor=blue,
	urlcolor=blue
}
\title{Amsler surface logarithmic branch}
\author{Anton Yu. Kalmykov\thanks{\small{Corresponding author e-mail: anton@kalmykov.net}}\\\small{Independent researcher, Moscow, Russia}\\[0.5ex]}
\date{}

\begin{document}
\maketitle

\begin{abstract}
	I study the exact logarithmic family of Amsler-type sine--Gordon seeds $\omega_\xi(x,y)=Y_\xi(xy)$, specified on the two punctured $u$-half-axes by $Y_\xi(u)=\omega_0+\xi\log|u|+o(1)$ and $uY_\xi'(u)\to\xi$. For arbitrary $\omega_0\in\mathbb R$, an exact Volterra representation yields a unique zero-slope outer profile $Y_0$ and proves $Y_\xi\to Y_0$ in $C^\infty_{\mathrm{loc}}$ away from $u=0$. The profile extends smoothly through $u=0$, with $Y_0(0)=\omega_0$ and $Y_0'(0)=\sin\omega_0$. With fixed anchor data, the Gauss--Weingarten reconstructions converge locally smoothly in each punctured quadrant to the reconstruction of $Y_0(xy)$. The limit is an immersion precisely where $\sin Y_0(xy)\ne0$; its rank is not prescribed in advance. An exponentially thin inner layer has the universal profile $\omega_0-a$, which proves that outer convergence is not uniform near either coordinate axis and describes the associated frame and tangent layers. The zero-slope outer profile is the unique regular scalar Goursat profile with the same constant data $\omega_0$ on both axes. Under the constant-data identification used in the cited Chebyshev-atlas construction, this is the regular Amsler--Goursat profile. After matching the fixed frame and position gauges by a rigid motion on each punctured quadrant, with the opposite-quadrant motion obtained by conjugating the half-turn, the reconstructed immersions converge to that regular branch. Numerical truncation and finite-precision diagnostics are kept separate from the exact analytic statements.
\end{abstract}



\newpage\tableofcontents
\newpage

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

The sine--Gordon equation arises as the compatibility condition for the Gauss equations of pseudospherical surfaces in asymptotic coordinates. The classical analysis of Amsler surfaces and their singularities originates in Amsler's work~\cite{Amsler1955}.

The present paper studies a different, specific issue: the singular logarithmic family, its zero-slope outer limit, and the nonuniform inner transition near the coordinate axes. The cited classical works are used only for the geometric background and the historical Amsler context; they are not sources for the logarithmic construction or for the limiting estimates proved here.

The purpose of this paper is to analyze a logarithmic family of Amsler-type sine--Gordon seeds on the two sides of the excluded coordinate axes. The analysis identifies its zero-slope outer limit with the unique regular scalar Goursat solution having the same constant axial data. Under the cited Chebyshev-atlas convention, this solution is the regular Amsler--Goursat profile. The analysis also resolves the exponentially thin inner layers that prevent uniform convergence up to the axes. The exact analytical statements are kept distinct from the finite-start numerical construction and its diagnostics.

\section{The logarithmic seed}

Let
\[
u=xy,\qquad \omega(x,y)=Y(u),
\]
and consider the sine--Gordon equation
\begin{equation}\label{eq:SG}
	\omega_{xy}=\sin\omega.
\end{equation}
Since $\omega_x=yY'(u)$ and $\omega_{xy}=Y'(u)+uY''(u)$, equation \eqref{eq:SG} reduces to
\begin{equation}\label{eq:seed-ode}
	(uY'(u))'=\sin Y(u).
\end{equation}
This equation is imposed separately on $u>0$ and $u<0$. Written as $uY''(u)+Y'(u)=\sin Y(u)$, its coefficient of $Y''$ vanishes at $u=0$; therefore this reduced equation supplies no ordinary pointwise second-derivative datum at the axis. No equation is evaluated at $u=0$ in what follows.

For the logarithmic branch, fix an angle parameter $\omega_0\in\R$ and a positive logarithmic slope $\xi>0$. The branch is specified asymptotically by
\begin{equation}\label{eq:log-asymptotic}
	Y(u)=\omega_0+\xi\log|u|+o(1),\qquad
	uY'(u)\longrightarrow\xi
	\quad\text{as }u\to0^\pm.
\end{equation}
In particular, $Y$ has no finite limit at $u=0$. The two signs of $u$ must be computed separately, because the transformed differential equations have opposite signs.

\subsection{Logarithmic independent variable}
Put
\[
t=\log|u|,\qquad V_\varepsilon(t)=Y(\varepsilon e^t),
\qquad \varepsilon\in\{+1,-1\}.
\]
A direct differentiation gives
\[
uY'(u)=V_\varepsilon'(t),\qquad
(uY'(u))'=\frac{1}{u}V_\varepsilon''(t).
\]
Thus \eqref{eq:seed-ode} becomes
\begin{equation}\label{eq:log-ode}
	V_\varepsilon''(t)=\varepsilon e^t\sin V_\varepsilon(t),
	\qquad \varepsilon=\sgn u.
\end{equation}
Equivalently, the positive and negative branches satisfy
\[
V_+''(t)=e^t\sin V_+(t),
\qquad
V_-''(t)=-e^t\sin V_-(t).
\]
The sign difference is determined by $u=\varepsilon e^t$ and must be retained on the negative half-axis.
The asymptotic conditions \eqref{eq:log-asymptotic} correspond to
\[
V_\varepsilon(t)-\omega_0-\xi t\longrightarrow0,
\qquad V_\varepsilon'(t)\longrightarrow\xi
\quad (t\to-\infty).
\]
The numerical construction starts at the finite value
\begin{equation}\label{eq:starting-data}
	t_S=-36,\qquad
	V_\varepsilon(t_S)=\omega_0+\xi t_S,\qquad
	V_\varepsilon'(t_S)=\xi.
\end{equation}
This is the leading logarithmic asymptotic data imposed at a large negative finite value of $t$; it approximates the limiting condition at $t=-\infty$. Separate Taylor-segment arrays are built for $\varepsilon=+1$ and $\varepsilon=-1$.

\subsection{Adaptive Taylor-segment evaluation}
The seed ODE is not integrated by Runge--Kutta. Instead, at each current point $t_c$ the solution of \eqref{eq:log-ode} is represented locally by a Taylor polynomial of degree $20$,
\begin{equation}\label{eq:taylor-segment}
	V_\varepsilon(t_c+s)\approx
	P_{t_c}(s)=\sum_{j=0}^{20}a_j s^j,
	\qquad a_0=V_\varepsilon(t_c),\quad
	a_1=V_\varepsilon'(t_c).
\end{equation}
Writing
\[
\sin P_{t_c}(s)=\sum_{j\geq0}b_j s^j,
\qquad e^{t_c+s}=e^{t_c}\sum_{k\geq0}\frac{s^k}{k!},
\]
coefficient comparison in \eqref{eq:log-ode} yields the recurrence
\begin{equation}\label{eq:taylor-recurrence}
	(j+2)(j+1)a_{j+2}
	=\varepsilon e^{t_c}
	\sum_{k=0}^{j}\frac{b_{j-k}}{k!},
	\qquad j=0,\ldots,18.
\end{equation}
The coefficients $b_j$ are obtained from the Taylor expansion of the sine of $P_{t_c}$. The polynomial and its derivative are evaluated by Horner's method.

The segment length is selected by the following rule, which is the one implemented in the browser evaluator. Starting with $R=10^{10}$, the code replaces $R$ by the smallest value of $|a_k|^{-1/k}$ among the nonzero coefficients with $k=15,\ldots,20$. If the resulting value is not positive or exceeds $10^{10}$, it sets $R=0.05$. The trial length is
\[
\Delta t=\min\{0.5,\,0.5R\}.
\]
For this trial interval, the residual
\[
\mathcal R(s)=P_{t_c}''(s)
-\varepsilon e^{t_c+s}\sin P_{t_c}(s)
\]
is evaluated at the thirteen points $s=j\Delta t/12$, $j=0,\ldots,12$. If the largest sampled residual exceeds $10^{-10}$, the step is multiplied by $0.8$ and the residual is recomputed. For the logarithmic branch this reduction is continued while the current step is greater than $10^{-5}$ and fewer than $60$ reductions have been made. For the regular branch, whose Taylor continuation starts from the degree-$40$ Maclaurin polynomial at $u=\pm0.5$, the corresponding stopping values are $10^{-4}$ and $40$ reductions. Thus these numbers are stopping thresholds for further reductions, not enforced lower bounds on accepted step lengths.

The sampled residual is now an acceptance condition for each appended segment. If the trial interval is shortened to end exactly at $t_{\max}$, the residual is recomputed on that shortened interval and the reduction loop is applied to the shortened step. A segment is not appended unless its thirteen-point sampled residual is at most $10^{-10}$; failure to meet this test before the branch-specific reduction limit raises an error and stops the reconstruction. The recorded `maxRes` is therefore the maximum of the accepted sampled residuals. This is still a sampled test, not a rigorous bound between sample points or a global error certificate. The Taylor-segment construction has a single counter capped at $4000$ iterations across the two sign branches. If either branch has not reached $t_{\max}$ when this cap is reached, the seed continuation is marked incomplete and the browser now stops before frame or position reconstruction. Thus the last-segment extrapolation fallback in the seed evaluator is not used to produce a displayed surface after an incomplete continuation. These are safeguards of the numerical implementation, not properties of the exact seed.

For both the logarithmic and regular Taylor continuations, the thirteen-point residual test is an enforced acceptance condition at the sampled locations. It is not a rigorous bound for the residual between sample points or for the accumulated error in the seed.

For a square parameter window $|x|,|y|\leq L$, one has $|u|=|xy|\leq L^2$. Since $t=\log|u|$, covering the product range requires a terminal value at least $\log L^2$ (for $L>0$). The numerical implementation chooses
\[
t_{\max}=\log\!\bigl(\max\{64,1.06L^2\}\bigr),
\qquad
e^{t_{\max}}=\max\{64,1.06L^2\}.
\]
Here $1.06$ gives a 6\% multiplicative overshoot of $L^2$ (an additive $\log(1.06)\approx0.05827$ in $t$ when $1.06L^2\geq64$); $64$ is a fixed lower floor for the terminal $|u|$, active when $1.06L^2\leq64$. Both are implementation choices, not constants derived from the sine--Gordon equation or analytic error estimates. They prescribe only the target continuation range: coverage follows only if the Taylor integration completes, and neither constant provides a bound for the accumulated numerical error.

\section{The Gauss--Weingarten reconstruction}

Let $(\e_1,\e_2,\nn)$ be a positively oriented orthonormal frame in $\R^3$, with $\nn=\e_1\times\e_2$. The immersion is reconstructed from
\begin{equation}\label{eq:position}
	r_x=\e_1,\qquad
	r_y=\cos\omega\,\e_1+\sin\omega\,\e_2.
\end{equation}
The frame equations used in the construction are
\begin{align}
	(\e_1)_x&=-\omega_x\e_2,
	& (\e_1)_y&=\sin\omega\,\nn,\label{eq:gw-e1}\\
	(\e_2)_x&=\omega_x\e_1+\nn,
	& (\e_2)_y&=-\cos\omega\,\nn,\label{eq:gw-e2}\\
	\nn_x&=-\e_2,
	& \nn_y&=-\sin\omega\,\e_1+\cos\omega\,\e_2.
	\label{eq:gw-n}
\end{align}
These are the orthonormal-frame Gauss--Weingarten equations for a pseudospherical surface in asymptotic Chebyshev coordinates, written with the orientation convention fixed above; compare Rogers and Schief ~\cite[Section~1.1, pp.~18--21]{RogersSchief2002}. The compatibility condition of this frame system is precisely \eqref{eq:SG}. In addition, the two expressions for the mixed derivative of $r$ agree:
\[
(r_x)_y=\sin\omega\,\nn=(r_y)_x.
\]
Consequently, an exact seed satisfying \eqref{eq:SG}, together with an exact solution of the frame system and compatible initial data, determines a local pseudospherical immersion on every region where the immersion is regular.

\subsection{The computational domain and its hyperbolic boundary}
Choose a window size $L>0$ and a positive cutoff satisfying
$0<u_{\min}<L^2$. This strict inequality is necessary for the truncated
logarithmic domain to have nonempty two-dimensional interior, since
$|xy|\leq L^2$ on the square window. If $u_{\min}>L^2$, the truncated
domain is empty; if $u_{\min}=L^2$, it consists only of the four corner
points and does not define a surface patch. The browser implementation
rejects both degenerate cases. The logarithmic branch is computed only where
\begin{equation}\label{eq:truncated-domain}
	|x|\leq L,\qquad |y|\leq L,\qquad |xy|\geq u_{\min}.
\end{equation}
The boundary from which the frame is initialized consists of the two hyperbolas
\begin{equation}\label{eq:hyperbolae}
	\Gamma_\varepsilon:\quad xy=\varepsilon u_{\min},
	\qquad \varepsilon\in\{+1,-1\}.
\end{equation}
The cutoff $u_{\min}$ is a numerical truncation parameter. It is not a natural boundary of the logarithmic solution: the analytic branch is specified on the punctured sides $u>0$ and $u<0$, while the computational construction avoids the singular limiting set $u=0$. In particular, the coordinate axes are not part of the logarithmic branch used here. Since the browser Taylor evaluator starts at $t_S=-36$, this implementation requires $u_{\min}\geq e^{-36}$; the supplied slider imposes exactly this lower bound. A smaller cutoff is admissible only after moving the finite seed start to $t_S\leq\log u_{\min}$ and recomputing the Taylor continuation from there.

For each sign $\varepsilon$, first construct the component with $x>0$ and $\sgn y=\varepsilon$. Put $s_0=\sqrt{u_{\min}}$ and parametrize \eqref{eq:hyperbolae} by
\begin{equation}\label{eq:hyperbola-param}
	x(\tau)=s_0e^{\tau/2},\qquad
	y(\tau)=\varepsilon s_0e^{-\tau/2}.
\end{equation}
Then $xy=\varepsilon u_{\min}$ and
\[
\dot x=\frac{x}{2},\qquad \dot y=-\frac{y}{2}.
\]
The point at $\tau=0$ is
\[
p_\varepsilon=(s_0,\varepsilon s_0).
\]
For the analytic estimates, normalize the frame and position at $p_\varepsilon$ by
\begin{equation}\label{eq:frame-initial-data}
	\begin{aligned}
		r_\xi(p_\varepsilon)&=(0,0,0),\qquad
		\e_{1,\xi}(p_\varepsilon)=(1,0,0),\\
		\e_{2,\xi}(p_\varepsilon)&=(0,\varepsilon,0),\qquad
		\nn_\xi(p_\varepsilon)=(0,0,\varepsilon).
	\end{aligned}
\end{equation}
These data are independent of $\xi$ and satisfy $\nn_\xi=\e_{1,\xi}\times\e_{2,\xi}$ for both signs. They specify the analytic anchor gauge used in the convergence proof; they are a rigid-motion normalization of the $x>0$ quadrant in each $u$-sign sector, not boundary data for the seed angle. The numerical demonstration uses a different, regular-reference gauge, explained below. Only the relative Euclidean placement of the two $u$-sign sectors depends on the chosen convention; it is not forced by the logarithmic problem on its excluded axes. The logarithmic seed itself is still evaluated only on
$|xy|\geq u_{\min}$.

\paragraph{Analytic anchor gauge and the gauge used by the demonstration.}
The normalization \eqref{eq:frame-initial-data} is the analytic anchor gauge, which we denote by $A$. It is useful for a realization-independent convergence proof because its initial frame and position are fixed explicitly and do not depend on $\xi$. The companion demonstration uses a different, regular-reference gauge, denoted by $D$. It first reconstructs the canonical regular solution $(F_{\mathrm{reg}},r_{\mathrm{reg}})$ with $F_{\mathrm{reg}}(0,0)=I$ and $r_{\mathrm{reg}}(0,0)=0$. For each sign $\sigma$, it then transports the regular axis data to $p_\sigma$ and uses those regular-reference values as the initial frame and position for the logarithmic branch. In the exact continuous problem this means
\[
F_{\xi}^{D}(p_\sigma)=F_{\mathrm{reg}}(p_\sigma),
\qquad
r_{\xi}^{D}(p_\sigma)=r_{\mathrm{reg}}(p_\sigma).
\]
Thus the demonstration does not apply an additional rigid motion to its logarithmic reconstruction: it initializes it directly in the regular reference gauge. Put
\[
Q_\sigma^+=\{(x,y):x>0,\ \sigma y>0\}.
\]
The analytic and demonstration gauges are related by the $\xi$-independent rigid motion defined explicitly in Section~\ref{sec:regular-branch-identification}, but the displayed identity is initially an identity only on $Q_\sigma^+$:
\[
F_{\xi}^{A}=R_\sigma F_{\xi}^{D},
\qquad
r_{\xi}^{A}=R_\sigma r_{\xi}^{D}+d_\sigma,
\qquad (x,y)\in Q_\sigma^+,
\]
where
\[
R_\sigma=F_{\mathrm{anc},\sigma}F_{\mathrm{reg}}(p_\sigma)^{\mathsf T},
\qquad d_\sigma=-R_\sigma r_{\mathrm{reg}}(p_\sigma),
\qquad T_\sigma(z)=R_\sigma z+d_\sigma.
\]
At $p_\sigma$ these identities give exactly the analytic data \eqref{eq:frame-initial-data}. The two gauges are each extended to the opposite quadrant by their own oriented half-turn law, with the proper ambient half-turn $S=\operatorname{diag}(-1,-1,1)$ from \eqref{eq:central-reflection}. For either gauge $G\in\{A,D\}$ the frame and position laws are
\[
F_\xi^G(-x,-y)=S F_\xi^G(x,y)S^{-1},
\qquad r_\xi^G(-x,-y)=S r_\xi^G(x,y).
\]
Substituting the relation $F_\xi^A=R_\sigma F_\xi^D$ and $r_\xi^A=R_\sigma r_\xi^D+d_\sigma$ from $Q_\sigma^+$ gives
\[
F_\xi^A(-x,-y)=(S R_\sigma S^{-1})F_\xi^D(-x,-y),
\qquad r_\xi^A(-x,-y)=(S R_\sigma S^{-1})r_\xi^D(-x,-y)+S d_\sigma.
\]
Consequently the gauge change on $-Q_\sigma^+$ is not $T_\sigma$ again, but its conjugate:
\[
T_\sigma^{\mathrm{opp}}=S\circ T_\sigma\circ S^{-1},
\qquad
R_\sigma^{\mathrm{opp}}=S R_\sigma S^{-1},
\qquad d_\sigma^{\mathrm{opp}}=S d_\sigma.
\]
In particular,
\[
F_{\xi}^{A}=R_\sigma^{\mathrm{opp}}F_{\xi}^{D},
\qquad
r_{\xi}^{A}=R_\sigma^{\mathrm{opp}}r_{\xi}^{D}+d_\sigma^{\mathrm{opp}}
\quad\text{on }-Q_\sigma^+.
\]
This is the required compatibility between the gauge change and the half-turn; using the same $R_\sigma,d_\sigma$ on both components would in general give the wrong opposite anchor. In particular, the zero-slope limit in gauge $D$ is the canonical regular reconstruction, whereas in gauge $A$ it is $T_\sigma\circ r_{\mathrm{reg}}$ on $Q_\sigma^+$ and $T_\sigma^{\mathrm{opp}}\circ r_{\mathrm{reg}}$ on $-Q_\sigma^+$. These rigid motions are independent of $\xi$ and preserve all local convergence statements and intrinsic metric and curvature statements. The numerical demonstration approximates the regular-reference anchor in gauge $D$ by transporting the regular axis data to $p_\sigma$. This anchor transport uses the adaptive RK4 step-doubling and sampled angle-increment acceptance tests specified below, with initial step proposal at most $0.02$ in $y$. The accepted state is re-orthonormalized. The displayed rigid-motion identities are exact for the continuous systems; the finite-step numerical anchor is an approximation and is not asserted to be exact.

\subsection{Frame transport along the hyperbola}
Along $\Gamma_\varepsilon$, differentiation is performed with the tangent operator
\[
\frac{\dd}{\dd\tau}
=\frac{x}{2}\partial_x-\frac{y}{2}\partial_y.
\]
Substituting \eqref{eq:gw-e1}--\eqref{eq:gw-n} and \eqref{eq:position} gives
\begin{align}
	\dot{\e}_1
	&=-\frac{x}{2}\omega_x\e_2
	-\frac{y}{2}\sin\omega\,\nn,\label{eq:hyp-e1}\\
	\dot{\e}_2
	&=\frac{x}{2}(\omega_x\e_1+\nn)
	+\frac{y}{2}\cos\omega\,\nn,\label{eq:hyp-e2}\\
	\dot{\nn}
	&=-\frac{x}{2}\e_2
	+\frac{y}{2}(\sin\omega\,\e_1-\cos\omega\,\e_2),\label{eq:hyp-n}\\
	\dot r
	&=\frac{x}{2}\e_1
	-\frac{y}{2}(\cos\omega\,\e_1+\sin\omega\,\e_2)\\
	&=\left(\frac{x}{2}-\frac{y}{2}\cos\omega\right)\e_1
	-\frac{y}{2}\sin\omega\,\e_2.
	\label{eq:hyp-r}
\end{align}
The last line is the component form used by the numerical transport: with $p_x=x/2$ and $p_y=-y/2$, its coefficients are $(p_x+p_y\cos\omega)$ and $p_y\sin\omega$. Thus the compact code expression
\[
(p_x+p_y\cos\omega)\e_1+p_y\sin\omega\,\e_2
\]
is exactly the displayed position equation, not a different transport law.

Here $\omega=Y(\varepsilon u_{\min})$ is constant along each hyperbola, but $\omega_x=yY'(xy)$ varies through the factor $y$. The continuous transport equations \eqref{eq:hyp-e1}--\eqref{eq:hyp-r} are independent of the chosen numerical integrator. The exact analytic gauge $A$ uses the anchor data \eqref{eq:frame-initial-data}; in the browser implementation, each sign hyperbola is initialized instead in the regular-reference gauge $D$ at $p_\sigma$ and parameterized by
\[
 x=s_0e^{\tau/2},\qquad y=\sigma s_0e^{-\tau/2},\qquad
 \tau=2\log(x/s_0).
\]
The values of $\omega=Y(\sigma u_{\min})$ and $Y'(\sigma u_{\min})$ are constant along the hyperbola and are evaluated once per sign. The factor $\omega_x=yY'(\sigma u_{\min})$ is evaluated at the corresponding RK stages.

The browser transports the twelve-component state $F=(\e_1,\e_2,\nn,r)$ by adaptive RK4 step-doubling in $\tau$. For a trial step $h$, let $F_h$ denote one RK4 step and $F_{h/2,h/2}$ the result of two successive half-steps. The normalized local comparison is
\[
 E_\tau=\max_{0\leq j<12}
 \frac{|(F_{h/2,h/2})_j-(F_h)_j|}
 {15\bigl(10^{-10}+10^{-8}\max\{|F_j|,|(F_{h/2,h/2})_j|\}\bigr)}.
\]
A step is accepted only if $E_\tau\leq1$, all components of the two-half-step state are finite, and its frame can be re-orthonormalized. The accepted state is the two-half-step result, followed by Gram--Schmidt orthonormalization of the first two frame vectors and resetting $\nn=\e_1\times\e_2$. The nominal step is at most $0.05$ in $\tau$; after acceptance the next proposal is multiplied by $\min\{2,\max\{0.5,0.9E_\tau^{-1/5}\}\}$ (with factor $2$ when $E_\tau=0$). Rejected steps are halved. If no step is accepted within 50 trials, if the step falls below $10^{-12}$, or if more than 200000 accepted steps are needed for one target interval, the reconstruction stops with an explicit error. Since $\omega$ is constant along a boundary hyperbola, this transport does not use a separate sampled angle-increment test.

For efficiency, each sign hyperbola is still swept once from its anchor in the two monotone directions of $\tau$. Accepted frame states are retained at all requested $x$-grid nodes, so the subsequent column integrations do not restart the hyperbola integration for every column. The analytic anchor gauge $A$ remains the exact normalization used in the convergence argument; the browser computation uses gauge $D$, and the two are related by the $\xi$-independent rigid motion displayed above.

\subsection{Column propagation away from the hyperbola} 
Once the data on $\Gamma_\varepsilon$ have been computed, fix $x>0$ and propagate from $y=\varepsilon u_{\min}/x$ towards the corresponding edge of the window. For this stage one uses only the $y$-connection:
\begin{align}
	\partial_y\e_1&=\sin\omega\,\nn,
	&\partial_y\e_2&=-\cos\omega\,\nn,\label{eq:y-frame-1}\\
	\partial_y\nn&=-\sin\omega\,\e_1+\cos\omega\,\e_2,
	&\partial_y r&=\cos\omega\,\e_1+\sin\omega\,\e_2.
	\label{eq:y-frame-2}
\end{align}
For the logarithmic branch, introduce the coordinate $z=\log|y|$, with $y=\delta e^z$ and $\delta=\operatorname{sgn}y$ fixed along a column:
\begin{align}
\partial_z\e_1&=y\sin\omega\,\nn,
&\partial_z\e_2&=-y\cos\omega\,\nn,\nonumber\\
\partial_z\nn&=y(-\sin\omega\,\e_1+\cos\omega\,\e_2),
&\partial_z r&=y(\cos\omega\,\e_1+\sin\omega\,\e_2).
\label{eq:log-y-frame-connection}
\end{align}
For the logarithmic branch, the browser uses this logarithmic coordinate $z=\log|y|$ for the column transport; this avoids taking vanishingly small steps in $y$ when the product cutoff is as small as $|xy|=e^{-36}$ (so that $|y|=e^{-36}/|x|$ on a column). In the regular ($\xi=0$) branch, where the seed is smooth at the axes, the browser instead advances directly in $y$. Both branches use the same adaptive RK4 step-doubling acceptance tests. For a proposed step $h$ in the relevant independent variable ($z$ for the logarithmic branch and $y$ for the regular branch), the sampled angle list consists of the already known starting value $\omega_{\mathrm{start}}$, followed by the quarter-step, midpoint, three-quarter-step, and endpoint values. The maximum absolute increment over all four consecutive differences, including the first quarter-step difference from $\omega_{\mathrm{start}}$, must not exceed $0.10$ radians. In the logarithmic branch the signed coordinate $y=\delta e^z$ is also evaluated at every RK stage, because $d/dz=y\,d/dy$. The algorithm then computes one RK4 step of length $h$ and two consecutive RK4 half-steps, using the corresponding seed-angle values and, in the logarithmic branch, the corresponding signed $y$ factors at the RK stages. Let $F$ denote the state at the beginning of the proposed step. With $F_h$ denoting the full-step result and $F_{h/2,h/2}$ the two-half-step result, the normalized local comparison is
\[
 E_h=\max_{0\leq j<12}
 \frac{|(F_{h/2,h/2})_j-(F_h)_j|}
 {15\bigl(10^{-10}+10^{-8}\max\{|F_j|,|(F_{h/2,h/2})_j|\}\bigr)}.
\]
A step is accepted only if both the angle-increment test and $E_h\leq1$ hold and the resulting frame can be re-orthonormalized. Otherwise the step is halved and both tests are repeated. The accepted state is the two-half-step result; the first two frame vectors are then orthonormalized by Gram--Schmidt and the third is reset to their cross product. At the start of each new accepted-step loop, the nominal proposal is reset to $h=\min(0.5,z_{\rm rem})$ in the logarithmic coordinate or $h=\operatorname{sgn}(y_{\rm rem})\min(0.02,|y_{\rm rem}|)$ in the regular coordinate. A rejected trial halves the current proposal. After an accepted step, the next loop restarts from the nominal cap; the column integrator does not enlarge the next proposal according to the preceding error estimate. (The boundary-hyperbola integrator has its own post-acceptance step-growth rule, stated separately.) There is no silent subdivision cap: if no acceptable step is found after 50 halvings, if the step falls below $10^{-12}$ in its current independent variable, or if more than 200000 accepted steps are required for one grid interval, reconstruction stops with an explicit error. Thus the logarithmic-column method remains resolved at exponentially small $|y|$ without attempting a step of order $e^{-36}$ in the original coordinate.

The step-doubling comparison is a numerical local error estimator, not a rigorous global error bound. Likewise, the quarter-point angle test is a sampled control and cannot by itself rule out an arbitrarily narrow unresolved oscillation between samples. Its role is to force additional refinement when the seed angle varies rapidly on the resolved interval; it is not a theorem about the exact maximum of $|\omega_y|$.

For the logarithmic branch, a column-specific seed evaluator first locates its starting Taylor segment by binary search in the segment array of length $M$, at cost $O(\log M)$. During a nondecreasing sequence of queries in $t=\log|xy|$, its segment cursor advances across each crossed boundary. Adaptive step-doubling also makes nonmonotone queries: a rejected trial is retried at an earlier endpoint, and the two-half-step stages revisit the midpoint after the full-step endpoint has been evaluated. The implementation therefore restores the cursor by binary search whenever a query moves backwards, and resumes forward traversal from the restored segment. If a column serves $Q$ total stage queries (including full steps, half steps, and rejected retries), makes $B$ backward-query restorations, and crosses $S$ segment boundaries during forward traversals, its lookup cost is $O(\log M+Q+S+B\log M)$. This bound explicitly includes the RK-stage and retry lookups; it does not assert a uniform $O(1)$ cost per stage. Across $C$ independently initialized columns, the corresponding bound is $O(C\log M+\sum_c(Q_c+S_c+B_c\log M))$.

The accepted frame state is the two-half-step RK4 result. After each accepted adaptive step, the first two frame vectors are re-normalized by Gram--Schmidt and the third is reset to their cross product. The step-doubling comparison and angle-increment test control local numerical refinement; they do not change the $y$-connection itself and do not provide a rigorous global error bound.

The opposite two quadrants are recovered using the symmetry of the oriented Gauss--Weingarten system. Define the proper half-turn
\[
S=\operatorname{diag}(-1,-1,1),\qquad \det S=1.
\]
With the common normalization above, the symmetry laws are
\begin{equation}\label{eq:central-reflection}
	\begin{aligned}
		r(-x,-y)&=S r(x,y),\\
		\e_1(-x,-y)&=-S\e_1(x,y),\qquad
		\e_2(-x,-y)=-S\e_2(x,y),\\
		\nn(-x,-y)&=S\nn(x,y).
	\end{aligned}
\end{equation}
Since $\omega(-x,-y)=\omega(x,y)$, substitution verifies that these laws are compatible with the frame equations; the prescribed anchor data are consistent with this half-turn construction. Uniqueness of the corresponding first-order transport systems then gives the relation on the reconstructed opposite components. Thus the two quadrants with $x>0$ are integrated, while the two quadrants with $x<0$ are filled by this proper rotation, not by the central inversion $-I$. This construction does not assert a smooth extension across the excluded axes. The half-turn relation is a relation between the two opposite quadrants within the same $u$-sign sector; it does not identify the independently normalized $u$-sign sectors with one another.

\section{Geometry and curvature}

The metric induced by \eqref{eq:position} is
\begin{equation}\label{eq:first-form}
	I=\dd x^2+2\cos\omega\,\dd x\,\dd y+\dd y^2,
	\qquad \det(I)=1-\cos^2\omega=\sin^2\omega.
\end{equation}
Differentiating \eqref{eq:position} and using the frame equations gives
\[
r_{xx}=-\omega_x\e_2,\qquad
r_{xy}=\sin\omega\,\nn,\qquad
r_{yy}=-\sin\omega\,\omega_y\e_1
+\cos\omega\,\omega_y\e_2.
\]
The frame-based mixed coefficient is therefore
\begin{equation}\label{eq:second-form}
	q=2\sin\omega,\qquad II_{\mathrm{frame}}=q\,\dd x\,\dd y.
\end{equation}
At every point where $\sin\omega\neq0$, the parametrization is a regular immersion and $II_{\mathrm{frame}}$ is its classical second fundamental form with respect to $\nn$. At points where $\sin\omega=0$, the parametrization loses rank: the displayed tensor is only the coefficient supplied by the extended orthonormal frame system, not the classical second fundamental form of a regular immersion. In particular, the ordinary Gaussian curvature of a regular immersion is not defined at such points. On the regular set,
\begin{equation}\label{eq:curvature}
	K=\frac{LN-M^2}{EG-F^2}
	=-\frac{\sin^2\omega}{\sin^2\omega}=-1.
\end{equation}
This is the exact geometric curvature statement. It follows from the Gauss--Weingarten system and the sine--Gordon equation, not from the numerical curvature display.

The set $\sin\omega=0$ is different: there $\det(I)=0$, so the parametrization loses rank and the ordinary Gaussian curvature of a regular immersion is not defined. Since $\omega=Y(xy)$, these loci are level sets
\[
Y(xy)=k\pi,\qquad k\in\mathbb Z,
\]
and, whenever the corresponding root $u_k$ exists, they lie on hyperbolas $xy=u_k$. A mesh cell crossed by such a curve must not be interpreted as a regular cell with a different value of curvature.

\paragraph{The coordinate axes and the outer-limit profile.}
The zero-slope outer profile $Y_0$ constructed in Section~\ref{sec:xi-zero-limit} extends smoothly through $u=0$ as a scalar profile, with $Y_0(0)=\omega_0$. Consequently, the limiting angle has the one-sided axis trace $\omega_0$ in each sign sector. The limiting first-form matrix on either axis has determinant $\sin^2\omega_0$. Thus no rank-one conclusion is valid for arbitrary $\omega_0$: the outer reconstruction is regular at the axis whenever $\sin\omega_0\ne0$, while rank loss at the axis can occur only in the exceptional case $\sin\omega_0=0$. If $q_0(u)=2\sin Y_0(u)$ denotes the interior frame-based mixed coefficient of $II_{\mathrm{frame}}$, then its one-sided axis trace is
\begin{equation}\label{eq:outer-II-axis-trace}
	\lim_{u\to0^\pm}q_0(u)=2\sin\omega_0.
\end{equation}
More generally, in the punctured domain its rank is determined by the level condition $Y_0(xy)\in\pi\mathbb Z$. In the exceptional case $\omega_0\in\pi\mathbb Z$, uniqueness of the regular scalar Goursat problem gives $Y_0\equiv\omega_0$; hence the outer reconstruction has rank one throughout, and the frame-based coefficient $2\sin\omega_0=0$ is not a classical second fundamental form of a regular immersion. This is a special case, not the generic rank behavior for arbitrary $\omega_0$.

The logarithmic family has a nontrivial inner layer adjacent to either axis. For fixed $a>0$ and $\sigma\in\{-1,1\}$, on $xy=\sigma e^{-a/\xi}$ the angle tends to $\omega_0-a$, whereas the outer profile tends to $Y_0(0)=\omega_0$. The two relevant coefficient limits therefore differ by the exact amount
\begin{equation}\label{eq:outer-inner-coefficient-gap}
	\begin{aligned}
		&\Bigl((2\cos(\omega_0-a)-2\cos\omega_0)^2
		+(2\sin(\omega_0-a)-2\sin\omega_0)^2\Bigr)^{1/2}\\
		&\hspace{35mm}=4\left|\sin\frac a2\right|.
	\end{aligned}
\end{equation}
In particular, $a_*=\pi$ gives a nonzero discrepancy for every $\omega_0$. The frame-based mixed coefficient $q$ alone also fails to converge uniformly: choose $a_*>0$ with $\sin(\omega_0-a_*)\ne\sin\omega_0$, which is always possible. The metric cross coefficient alone is handled analogously by choosing $\cos(\omega_0-a_*)\ne\cos\omega_0$. For the side $y=0$, fix $x_0>0$ and take $y_\xi=\sigma e^{-a_*/\xi}/x_0$. For the side $x=0$, fix $y_0$ with $\operatorname{sgn}(y_0)=\sigma$ and take $x_\xi=e^{-a_*/\xi}/|y_0|$. These moving points converge to the selected axis points, while the coefficient-pair gap tends to the value in \eqref{eq:outer-inner-coefficient-gap}. Consequently, the pair consisting of the metric cross coefficient and the frame-based mixed coefficient does not converge uniformly in any neighborhood meeting either axis. This is the singular-perturbation character of the limit; it does not imply that the outer-limit map has rank one.

For each fixed $\xi>0$, the logarithmic branch is defined only for $xy\ne0$. No pointwise classical second fundamental form is assigned to that fixed-$\xi$ branch on the excluded axes. The axis statements above concern the smooth outer-limit profile and the moving inner-layer limits. In particular, when $\sin\omega_0\ne0$, the outer trace $2\sin\omega_0$ is the classical mixed second-form coefficient of the regular limiting immersion on either axis. If $\sin\omega_0=0$, the limiting parametrization has rank one on the axes, and this trace is only the frame-based coefficient; no classical second fundamental form is defined there. This does not extend any fixed-$\xi$ logarithmic seed across an axis, nor does it identify the independently anchored sign sectors by one common Euclidean placement.

\subsection{Regular Goursat identification and the Amsler branch}
\label{sec:regular-branch-identification}

Let $\omega_{\mathrm{reg}}$ denote the regular branch named Amsler--Goursat in the cited regular-branch construction in the Chebyshev atlas~\cite{KalmykovTimmermansAtlas2026}, with constant axial data
\[
\omega_{\mathrm{reg}}(x,0)=\omega_0,
\qquad
\omega_{\mathrm{reg}}(0,y)=\omega_0.
\]
We use the constant-data reduction stated in that cited construction; the scalar uniqueness argument identifying the outer profile with the corresponding regular Goursat solution is proved here. The reduction writes
\[
\omega_{\mathrm{reg}}(x,y)=Y_{\mathrm{reg}}(xy),
\qquad Y_{\mathrm{reg}}(0)=\omega_0,
\]
where $Y_{\mathrm{reg}}$ is smooth through $u=0$ and satisfies $(uY_{\mathrm{reg}}')'=\sin Y_{\mathrm{reg}}$ for $u\ne0$.

The outer profile $Y_0$ has the same regularity and satisfies the same scalar equation off $u=0$. More precisely, the Volterra identity \eqref{eq:xi-outer-u-derivative} gives
\[
Y_0'(u)=\int_0^1\sin Y_0(\tau u)\,\dd\tau,
\qquad Y_0(0)=\omega_0,
\]
and the same identity holds for any smooth regular solution of the scalar ODE: integrate $(uY')'=\sin Y$ from $0$ to $u$, using $uY'(u)\to0$. This regular scalar solution is unique. Indeed, if $Y_1,Y_2$ are two such solutions with the same value at zero, then
\[
(Y_1-Y_2)'(u)
=\int_0^1\bigl(\sin Y_1(\tau u)-\sin Y_2(\tau u)\bigr)\,\dd\tau.
\]
Writing $D=Y_1-Y_2$ and $M(r)=\sup_{|u|\le r}|D(u)|$, the Lipschitz bound for sine yields
\[
|D(u)|\le\int_0^{|u|}M(s)\,\dd s,
\qquad M(r)\le\int_0^r M(s)\,\dd s.
\]
Gronwall's inequality with zero initial value gives $M(r)=0$. Hence
\begin{equation}\label{eq:outer-regular-seed-identification}
	Y_0(u)=Y_{\mathrm{reg}}(u),
	\qquad
	\omega_{\mathrm{out}}(x,y)=\omega_{\mathrm{reg}}(x,y)
\end{equation}
on the common domain.

The identification also holds for the reconstructed immersion, not merely for the angle. Let $(F_{\mathrm{reg}},r_{\mathrm{reg}})$ be the canonical regular Gauss--Weingarten reconstruction, normalized by $F_{\mathrm{reg}}(0,0)=I$ and $r_{\mathrm{reg}}(0,0)=0$. For each sign $\sigma$, let $F_{\mathrm{anc},\sigma}$ be the frame matrix specified by
\eqref{eq:frame-initial-data}, and define
\[
R_\sigma=F_{\mathrm{anc},\sigma}
F_{\mathrm{reg}}(p_\sigma)^{\mathsf T}\in SO(3),
\qquad
d_\sigma=-R_\sigma r_{\mathrm{reg}}(p_\sigma).
\]
The rigid motion $T_\sigma(z)=R_\sigma z+d_\sigma$ is independent of $\xi$. The transformed regular frame $R_\sigma F_{\mathrm{reg}}$ and position $T_\sigma(r_{\mathrm{reg}})$ have exactly the anchor data \eqref{eq:frame-initial-data}. By \eqref{eq:outer-regular-seed-identification} they solve the same Gauss--Weingarten and position systems as $(F_{\mathrm{out}},r_{\mathrm{out}})$; uniqueness from the common anchor therefore gives
\[
F_{\mathrm{out}}=R_\sigma F_{\mathrm{reg}},
\qquad
r_{\mathrm{out}}=T_\sigma(r_{\mathrm{reg}})
\quad\text{on }Q_\sigma^+.
\]
On the opposite component $-Q_\sigma^+$ the corresponding identity is instead
\[
F_{\mathrm{out}}=S R_\sigma S^{-1}F_{\mathrm{reg}},
\qquad
r_{\mathrm{out}}=(S\circ T_\sigma\circ S^{-1})(r_{\mathrm{reg}}),
\]
which follows by applying \eqref{eq:central-reflection} separately to the two gauge reconstructions. The rigid motion is therefore conjugated by the half-turn; it is not the same $T_\sigma$ on both components.
Consequently, the local smooth convergence of $(F_\xi,r_\xi)$ proved above is convergence to the regular Goursat reconstruction itself, expressed in the fixed anchor gauge. Under the cited atlas identification just stated, this is the regular Amsler--Goursat reconstruction. This limiting map is an immersion precisely on the open set where $\sin Y_0(xy)\ne0$. At points where $Y_0(xy)\in\pi\mathbb Z$, its differential has rank one. In particular, if $\omega_0\in\pi\mathbb Z$, then $Y_0\equiv\omega_0$ and the limiting map has rank one throughout. The rigid motion may depend on the sign sector because the two $u$-sign sectors were anchored independently. On the opposite component it is the conjugated rigid motion just displayed. Thus the identification is quadrantwise: the symmetry relates separately assigned reconstructions, and the PDE on the disconnected punctured quadrants does not impose a common Euclidean placement across the excluded axes. This is a sectorwise identification and does not assert a single common Euclidean placement across the axes for the independently normalized logarithmic family.

\subsection{Discrete curvature diagnostic}
For visualization only, the implementation estimates curvature from the
reconstructed nodal positions. On a cell with vertices
$r_{00},r_{10},r_{01},r_{11}$, let the side lengths be
$\Delta x=X_{i+1}-X_i$ and $\Delta y=Y_{j+1}-Y_j$. The fine-cell
approximations at the cell centre are
\[
 r_x^h=\frac{(r_{10}-r_{00})+(r_{11}-r_{01})}{2\Delta x},\qquad
 r_y^h=\frac{(r_{01}-r_{00})+(r_{11}-r_{10})}{2\Delta y},
\]
\[
 r_{xy}^h=\frac{r_{11}-r_{10}-r_{01}+r_{00}}
                  {\Delta x\,\Delta y},\qquad
 A_h=\nrm{r_x^h\times r_y^h}^{\,2}.
\]
When $A_h>10^{-24}$, set
$n_h=(r_x^h\times r_y^h)/\sqrt{A_h}$ and
$M_h=r_{xy}^h\cdot n_h$. The fine-cell curvature estimate is
\begin{equation}\label{eq:discrete-curvature}
 K_h=-\frac{M_h^2}{A_h}.
\end{equation}
\begin{samepage}
The expression \eqref{eq:discrete-curvature} is an
\emph{asymptotic-coordinate curvature proxy}, not a complete discrete
Gaussian-curvature estimator. It uses the exact asymptotic-coordinate
identities $L=N=0$ and estimates only the mixed normal coefficient $M_h$.
The numerically reconstructed nodal positions are not constrained to satisfy
these two pure-normal identities exactly. Consequently, this proxy does not
measure errors represented by nonzero discrete pure normal coefficients
$L_h$ or $N_h$. In particular, agreement between the fine and doubled values
of this same proxy does not test those omitted coefficients. A full discrete
curvature estimator would require independent estimates of all three second
fundamental-form coefficients and would use
\[
 K_h^{\mathrm{full}}=\frac{L_hN_h-M_h^2}{A_h}.
\]
That extended estimator is not implemented here; the displayed curvature
mode is therefore interpreted only as a visualization of the asymptotic-
coordinate proxy, not as a complete curvature-error test for the numerical
immersion.
\end{samepage}

The doubled-cell estimate uses the four outer nodes
$(i-1,j-1)$, $(i+1,j-1)$, $(i-1,j+1)$, and $(i+1,j+1)$.
On that neighboring $2h$ rectangle the same mixed-difference formula is used
with $\Delta x_{2h}=X_{i+1}-X_{i-1}$ and
$\Delta y_{2h}=Y_{j+1}-Y_{j-1}$; both first derivatives and the area
factor $A_{2h}=\nrm{r_x^{2h}\times r_y^{2h}}^2$ are recomputed from its
four outer positions. The resulting estimate is denoted by $K_{2h}$.
This is a displaced-neighborhood consistency check, not a same-point
refinement estimate: on a uniform grid the fine-cell centre is
$((i+\tfrac12)h_x,(j+\tfrac12)h_y)$, whereas the doubled rectangle is
centred at $(ih_x,jh_y)$. On the actual nonuniform grid the two physical
centres are computed from the corresponding coordinate averages and are
not asserted to coincide. Accordingly, $|K_h-K_{2h}|$ is used only as a
screening criterion for local consistency, not as a pointwise error estimate.

For the logarithmic branch, node validity alone is not sufficient: each
complete stencil rectangle must remain in one connected component of the
truncated domain. If a rectangle is
$[X_{i_0},X_{i_1}]\times[Y_{j_0},Y_{j_1}]$, the implementation requires
$X_{i_0}X_{i_1}>0$, $Y_{j_0}Y_{j_1}>0$, and
\[
\min(|X_{i_0}|,|X_{i_1}|)\min(|Y_{j_0}|,|Y_{j_1}|)\geq u_{\min}.
\]
These conditions exclude rectangles crossing either coordinate axis and
ensure that the whole rectangle, not merely its corners, lies in
$|xy|\geq u_{\min}$. The test is applied separately to both the fine and
doubled rectangles. In addition, all four corners of each stencil must be
marked as reconstructed nodes. In the regular ($u_{\min}=0$) branch the
axes are part of the domain, so the sign-component exclusion is not applied.
A cell is eligible for a curvature colour only if these domain tests hold
and $A_h>10^{-24}$ and $A_{2h}>10^{-24}$. It must also pass the
neighborhood-consistency test
\[
                    |K_h-K_{2h}|\leq 0.02.
\]

Singular-level screening is performed separately on both rectangles before
$K_h$ and $K_{2h}$ are compared. For either stencil rectangle
\[
R=[X_{i_0},X_{i_1}]\times[Y_{j_0},Y_{j_1}],
\]
the implementation samples the seed on its own $5\times5$ tensor grid
\[
 x_a=X_{i_0}+\frac{a}{4}\Delta x_R,\qquad
y_b=Y_{j_0}+\frac{b}{4}\Delta y_R,
\qquad 0\leq a,b\leq4,
\]
where $\Delta x_R=X_{i_1}-X_{i_0}$ and
$\Delta y_R=Y_{j_1}-Y_{j_0}$. It records
$\omega_{ab}=Y(x_ay_b)$ and $s_{ab}=\sin\omega_{ab}$. A stencil rectangle
is marked as a detected crossing if an adjacent horizontal or vertical
sample pair has a strict sign change, or if its sampled angle range
$[\omega_{\min},\omega_{\max}]$ contains an integer multiple of $\pi$.
The angle-range test also catches a sampled value that lands exactly on a
singular level.

For the unresolved-near-level screen on each rectangle separately, the code
computes
\[
 s_{\min,R}=\min_{a,b}|s_{ab}|,\qquad
 D_{\max,R}=\max_{a,b}|Y'(x_ay_b)|,
 \qquad
 \Delta u_{\max,R}=\max_{\text{adjacent pairs}}
       |x_ay_b-x_{a'}y_{b'}|,
\]
where adjacent pairs are horizontal or vertical neighbors in that rectangle's
$5\times5$ grid. With
$h_{\max,R}=\max(\Delta x_R,\Delta y_R)$ and
$\tau_{s,R}=\min(0.02,10h_{\max,R}^2)$, a rectangle with no detected
crossing is nevertheless rejected as unresolved when
\[
 s_{\min,R}\leq \tau_{s,R}+2D_{\max,R}\Delta u_{\max,R}.
\]
A curvature comparison is discarded if either the fine rectangle or the
doubled rectangle is flagged by either screen. This applies the singular-level
filter to the entire displaced $2h$ stencil, not just to the smaller fine
cell. These are sample-based safety heuristics: $D_{\max,R}$ is the maximum
of sampled derivative values, not a certified supremum of $|Y'|$ over the
rectangle. Consequently, the two $5\times5$ tests can detect sampled interior
crossings and reject rectangles near their sampled safety envelopes, but they
do not prove that no narrower singular-level crossing can occur between
sample points. A coloured cell is accepted by the stated discrete diagnostic;
it is not certified by interval-arithmetic exclusion of every possible
singular crossing.
A missing stencil, a failed area test, a sampled crossing, a cell rejected by
the sampled safety envelope, or a failed $|K_h-K_{2h}|$ test is not assigned a
curvature colour. Pink--grey denotes a crossing detected by the sample;
grey denotes an unavailable, ill-conditioned, near-level, or unresolved cell.
Grey does not mean that $K\ne-1$. The colour scale is absolute: blue
represents $K=-1$, and the red endpoint represents $|K+1|\geq0.02$.

\section{Summary of the numerical procedure}

For clarity, the exact analytic normalization and the numerical browser implementation should be distinguished. The following steps summarize the continuous reconstruction together with the browser discretization; the two frame gauges are distinguished explicitly in Step~3.
\begin{enumerate}[label=\arabic*.]
	\item Choose $(\omega_0,\xi)$ with $\xi>0$, a window size $L>0$, and a cutoff $0<u_{\min}<L^2$ so that the reconstructed domain has nonempty two-dimensional interior. For the browser implementation described here, additionally require $u_{\min}\geq e^{-36}$; its slider enforces this restriction. An implementation intended to use a smaller cutoff must instead move the seed start to some $t_S\leq\log u_{\min}$ and construct the Taylor continuation from that starting point.
	\item Solve the two logarithmic seed equations \eqref{eq:log-ode}, for $u>0$ and $u<0$, from the finite asymptotic starting data at $t_S=-36$ in the browser implementation, using adaptive degree-$20$ Taylor segments. The seed evaluator is valid only for $t=\log|u|\geq-36$. Its frozen fallback values $Y=\omega_0$, $Y'=0$ below that threshold are not evaluations of the logarithmic seed; corresponding points are excluded from the reconstructed branch by the validity mask.
	\item Use the fixed, $\xi$-independent analytic anchor gauge \eqref{eq:frame-initial-data} for the analytic reconstruction. The browser visualization instead uses the regular-reference gauge $D$: it transports the zero-slope regular Goursat frame and position to each anchor and initializes the logarithmic reconstruction with those values. This is a fixed gauge choice, not an additional evolution of the surface.
	\item In the browser gauge $D$, initialize each sign hyperbola $xy=\varepsilon u_{\min}$ from its regular-reference anchor and sweep it once in the parameter $\tau$ by adaptive RK4 step-doubling. Accept a step only when the normalized local comparison, finiteness test, and frame re-orthonormalization test pass; retain the accepted frame and position states at the requested $x$-nodes. The exact analytic gauge $A$ instead uses the explicit initial data \eqref{eq:frame-initial-data} and is not defined by this numerical sweep.
	\item For each positive $x$ column, propagate the frame and position away from the hyperbola by the $y$-connection. The logarithmic branch is integrated in $z=\log|y|$ and the regular branch in $y$, with adaptive RK4 step-doubling, sampled angle-increment control, and orthonormalization after each accepted step. If either test fails, halve the step and retry; stop only if a stated retry, minimum-step, or accepted-step limit is reached.
	\item Recover the opposite pair of quadrants by the oriented symmetry \eqref{eq:central-reflection}; retain only the truncated domain \eqref{eq:truncated-domain} and, optionally, truncate further at the first degeneracy curve.
	\item Render the immersion and, when requested, compute the separate finite-difference curvature diagnostic \eqref{eq:discrete-curvature}.
\end{enumerate}

The distinction between the two numerical methods is essential: local Taylor series approximate the logarithmic seed $Y$, whereas RK4 reconstructs the moving frame and the position vector. The seed ODE is not solved by RK4. The one-pass hyperbola sweep and Taylor-segment cursor reduce repeated work. The cursor advances across segment boundaries for nondecreasing stage queries and falls back to binary search after a backward query caused by a rejected trial or step-doubling stage. Its lookup cost therefore includes both forward boundary crossings and backward restorations. The adaptive column integrator retains the fourth-order RK4 formula and adds local step-doubling and sampled angle-increment acceptance tests; these numerical tests are not global error certificates.

\section{Scope and limitations}

The construction is a numerical realization of the logarithmic branch on a punctured, truncated parameter domain. It has several limitations that should remain explicit in any interpretation of the computed surface:
\begin{itemize}[leftmargin=2em]
	\item The asymptotic condition at $t=-\infty$ is replaced by the finite starting value $t_S=-36$ and its leading-order data.
	\item The region $|xy|<u_{\min}$ is not computed. This is a numerical cutoff around the logarithmic singular set, not a boundary condition imposed on the exact branch.
	\item For every fixed $\xi>0$, the coordinate axes are excluded and the logarithmic seed has no finite limit there. This limitation concerns the positive-$\xi$ family only: its zero-slope outer limit $Y_0(xy)$
	extends smoothly across $xy=0$ and is the regular Goursat branch.
	\item The opposite quadrants are supplied by the proper half-turn \eqref{eq:central-reflection}, together with its induced frame transformation. The two $u$-sign sectors are represented by the two independently anchored $x>0$ quadrants; their relative Euclidean placement is a convention, not a consequence of the PDE across the excluded axes. No global smooth gluing is asserted.
	\item RK4 integration, Taylor truncation, finite precision, and frame re-orthonormalization introduce numerical errors. The finite-difference curvature diagnostic is a consistency check, not a proof of the exact curvature identity. The code optimizations described above reorganize computations but do not change the mathematical reconstruction system.
\end{itemize}

On every regular part of the exact reconstruction, however, the governing Gauss--Weingarten system gives $K=-1$ identically.

\section{The singular limit as \texorpdfstring{$\xi\rightarrow0^+$}{xi tends to zero}}
\label{sec:xi-zero-limit}

This section concerns the exact logarithmic branches determined by the asymptotic conditions \eqref{eq:log-asymptotic}, not the finite-start numerical surrogate \eqref{eq:starting-data}. We first identify the outer limit and its first variation. We then resolve the exponentially thin inner layers adjacent to both coordinate axes. The two axes behave differently at the level of the moving frame because the chosen Gauss--Weingarten gauge contains $\omega_x$ in the $x$-connection but not $\omega_y$ in the $y$-connection.

\subsection{Volterra formulation and the outer limit}

For $\sigma\in\{+1,-1\}$ write
\[
V_{\xi,\sigma}(t)=Y_{\xi}(\sigma e^t),\qquad t=\log|u|.
\]
The exact asymptotic problem is equivalent to the Volterra equation
\begin{equation}\label{eq:xi-volterra}
	V_{\xi,\sigma}(t)=\omega_0+\xi t
	+\sigma\int_{-\infty}^{t}(t-s)e^s
	\sin V_{\xi,\sigma}(s)\,\dd s.
\end{equation}
Differentiating \eqref{eq:xi-volterra} twice gives \eqref{eq:log-ode}, and its integral term and first derivative tend to zero as $t\to-\infty$. The converse implication, from a solution of \eqref{eq:log-ode} with the two prescribed asymptotic conditions to the Volterra equation, is verified explicitly below. Suppose that $V_{\xi,\sigma}$ solves \eqref{eq:log-ode} and satisfies those conditions. Put $R(t)=V_{\xi,\sigma}(t)-\omega_0-\xi t$. Then
\[
R''(t)=\sigma e^t\sin V_{\xi,\sigma}(t),
\qquad R'(t)\to0,\quad R(t)\to0
\quad(t\to-\infty).
\]
Since $|R''(t)|\leq e^t$, the second derivative is absolutely integrable on every interval $(-\infty,t]$. Integrating once from $-\infty$ gives
\[
R'(t)=\sigma\int_{-\infty}^{t}e^s\sin V_{\xi,\sigma}(s)\,\dd s.
\]
The right-hand side is bounded in absolute value by $e^t$, so it is again integrable at $-\infty$. Integrating a second time and using $R(-\infty)=0$, Fubini's theorem (the absolute integral is bounded by $\int_{-\infty}^{t}(t-s)e^s\,\dd s=e^t$) yields
\[
R(t)=\sigma\int_{-\infty}^{t}(t-s)e^s\sin V_{\xi,\sigma}(s)\,\dd s.
\]
Thus every solution with the prescribed asymptotics satisfies the Volterra equation, not merely every Volterra solution the differential equation. Conversely, differentiating the Volterra equation twice gives \eqref{eq:log-ode}, while its integral term and first derivative tend to zero at $-\infty$; hence the two formulations are equivalent.

For completeness, on $(-\infty,T]$ the map acting on the bounded remainder $R(t)=V_{\xi,\sigma}(t)-\omega_0-\xi t$ has Lipschitz constant at most
\[
\sup_{t\leq T}\int_{-\infty}^{t}(t-s)e^s\,\dd s=e^T.
\]
For $T<0$ it is a contraction on the Banach space of bounded continuous remainders. This proves existence and uniqueness on that half-line; the solution then extends uniquely to every finite $t$ by the ordinary differential equation, since its second derivative is bounded by $e^t$. The integral representation also gives the uniform estimates
\begin{equation}\label{eq:xi-volterra-remainder}
	\left|V_{\xi,\sigma}(t)-\omega_0-\xi t\right|\leq e^t,
	\qquad
	\left|V'_{\xi,\sigma}(t)-\xi\right|\leq e^t.
\end{equation}

Let $V_{0,\sigma}$ denote the solution at $\xi=0$, and put $D_{\xi,\sigma}=V_{\xi,\sigma}-V_{0,\sigma}$. For $T<0$ sufficiently negative, define
\[
M_T=\sup_{t\leq T}\frac{|D_{\xi,\sigma}(t)|}{1+|t|}.
\]
For $s\leq t\leq T<0$ one has
\[
\frac{(t-s)(1+|s|)}{1+|t|}
\leq (t-s)+(t-s)^2.
\]
Subtracting the two Volterra equations, using $|\sin a-\sin b|\leq|a-b|$, and integrating the last bound yields
\begin{equation}\label{eq:xi-outer-weighted}
	M_T\leq \xi+3e^T M_T,
	\qquad
	M_T\leq\frac{\xi}{1-3e^T}
	\quad\text{if }3e^T<1.
\end{equation}
Differentiating the difference equation gives
\[
|D'_{\xi,\sigma}(t)-\xi|
\leq M_T e^t(2+|t|),\qquad t\leq T.
\]
The standard continuous-dependence estimate for the first-order form of \eqref{eq:log-ode} extends these bounds to any fixed finite $t$-interval. Differentiating the differential equation then gives the same order of convergence for every fixed number of $t$-derivatives. Consequently, for every compact interval $I\subset\mathbb R$ and every integer $m\geq0$,
\begin{equation}\label{eq:xi-outer-Cm}
	\|V_{\xi,\sigma}-V_{0,\sigma}\|_{C^m(I)}
	\leq C_{I,m}\,\xi
\end{equation}
for sufficiently small $\xi>0$.

The solution $V_{0,\sigma}$ is the zero-slope outer-limit profile already obtained in \eqref{eq:xi-outer-Cm}. Its relation to the single scalar profile $Y_0$ is fixed by
\[
  V_{0,\sigma}(t)=Y_0(\sigma e^t),
  \qquad \sigma\in\{-1,1\}.
\]
Here $Y_0$ is the unique outer-limit profile extended smoothly through $u=0$ in \eqref{eq:xi-outer-u-volterra}--\eqref{eq:xi-outer-expansion}. Thus the coefficient in the first-variation equation is the cosine of this same outer-limit profile, not a separately defined solution. Rewriting the Volterra equation in $u$ gives, with the integral understood as an oriented integral,
\begin{equation}\label{eq:xi-outer-u-volterra}
	Y_0(u)=\omega_0+
	\int_0^u
	\log\frac{|u|}{|s|}\,\sin Y_0(s)\,\dd s,
	\qquad u\ne0.
\end{equation}
Differentiation for $u\ne0$ yields
\begin{equation}\label{eq:xi-outer-u-derivative}
	Y_0'(u)=\frac1u\int_0^u\sin Y_0(s)\,\dd s
	=\int_0^1\sin Y_0(\tau u)\,\dd\tau.
\end{equation}
The last expression has a continuous limit at $u=0$. It then gives $Y_0'(0)=\sin\omega_0$ and, by repeated differentiation under the integral, shows that the extension is $C^\infty$ through $u=0$. In particular,
\begin{equation}\label{eq:xi-outer-expansion}
	Y_0(u)=\omega_0+u\sin\omega_0+O(u^2),\qquad u\to0.
\end{equation}
This regularity is a consequence of the integral representation, not of substituting $u=0$ into the reduced differential equation. The profile $Y_0$ is exactly the regular scalar profile for the constant Goursat data $(\omega_0,\omega_0)$, as proved in Section~\ref{sec:regular-branch-identification}. No restriction $\omega_0\in\pi\mathbb Z$ is imposed. In particular, $Y_0$ is nonconstant whenever $\sin\omega_0\ne0$.

Thus the valid outer-limit statement is
\begin{equation}\label{eq:xi-outer-Y}
	Y_\xi\longrightarrow Y_0
	\quad\text{in }C^\infty_{\mathrm{loc}}((0,\infty))
	\text{ and in }C^\infty_{\mathrm{loc}}(( -\infty,0)).
\end{equation}
It is local on the punctured $u$-axis and does not assert uniform convergence at $u=0$. The outer profile itself is the regular branch; the failure at $u=0$ is precisely the nonuniform inner-layer behavior established below.

\subsection{First variation of the seed}

Set
\[
Q_{\xi,\sigma}(t)=\frac{V_{\xi,\sigma}(t)-V_{0,\sigma}(t)}{\xi},
\qquad
A_{\xi,\sigma}(t)=\int_0^1
\cos\bigl(V_{0,\sigma}(t)+\theta(V_{\xi,\sigma}(t)-V_{0,\sigma}(t))\bigr)\,\dd\theta.
\]
The weighted estimate \eqref{eq:xi-outer-weighted} gives, for a fixed sufficiently negative $T$,
\[
|Q_{\xi,\sigma}(t)|\leq C_T(1+|t|),\qquad t\leq T,
\]
with a constant independent of sufficiently small $\xi>0$. Subtracting the two Volterra equations and using the integral form of the mean-value theorem gives the exact equation
\begin{equation}\label{eq:xi-seed-difference-quotient}
	Q_{\xi,\sigma}(t)=t+\sigma\int_{-\infty}^{t}(t-s)e^s
	A_{\xi,\sigma}(s)Q_{\xi,\sigma}(s)\,\dd s.
\end{equation}
Moreover, \eqref{eq:xi-outer-weighted} implies
$V_{\xi,\sigma}(s)-V_{0,\sigma}(s)\to0$ for every fixed $s$ as
$\xi\downarrow0$. Hence
\[
A_{\xi,\sigma}(s)\longrightarrow\cos V_{0,\sigma}(s)
\quad\text{for every fixed }s.
\]

We justify convergence of the difference quotients before passing to the limit in their integral equations. Differentiating \eqref{eq:xi-seed-difference-quotient} with respect to $t$ gives
\[
Q'_{\xi,\sigma}(t)=1+\sigma\int_{-\infty}^{t}
e^s A_{\xi,\sigma}(s)Q_{\xi,\sigma}(s)\,\dd s.
\]
The tail estimates above first give uniform bounds for $Q_{\xi,\sigma}$ and $Q'_{\xi,\sigma}$ on compact intervals contained in $(-\infty,T]$. We must also propagate these bounds to arbitrary finite intervals, since the desired convergence is local on the whole real line. Fix $B>T$ and, for $t\in[T,B]$, put
\[
H_{\xi,\sigma}(t)=t+\sigma\int_{-\infty}^{T}
(t-s)e^sA_{\xi,\sigma}(s)Q_{\xi,\sigma}(s)\,\dd s.
\]
The negative-tail estimate $|Q_{\xi,\sigma}(s)|\leq C_T(1+|s|)$ and $|A_{\xi,\sigma}|\leq1$ show that both $H_{\xi,\sigma}$ and its first derivative are uniformly bounded on $[T,B]$. Splitting the Volterra integral at $T$ gives
\[
Q_{\xi,\sigma}(t)=H_{\xi,\sigma}(t)
+\sigma\int_T^t(t-s)e^sA_{\xi,\sigma}(s)Q_{\xi,\sigma}(s)\,\dd s.
\]
Consequently,
\[
|Q_{\xi,\sigma}(t)|\leq C_B+(B-T)e^B
\int_T^t|Q_{\xi,\sigma}(s)|\,\dd s,
\]
so Gronwall's inequality gives a uniform bound for $Q_{\xi,\sigma}$ on $[T,B]$. Differentiating the split equation gives
\[
Q'_{\xi,\sigma}(t)=H'_{\xi,\sigma}(t)
+\sigma\int_T^t e^sA_{\xi,\sigma}(s)Q_{\xi,\sigma}(s)\,\dd s,
\]
and hence a uniform bound for $Q'_{\xi,\sigma}$ there as well. Since $B>T$ was arbitrary, the family is locally bounded and equicontinuous on all of $\mathbb R$. By Arzel\`a--Ascoli and a diagonal subsequence argument, every sequence $\xi_n\downarrow0$ has a subsequence converging uniformly on compact intervals to a continuous function $Z$. For $t$ in a fixed compact interval, the integrand in \eqref{eq:xi-seed-difference-quotient} is dominated on $s\leq t$ by
\[
C_I(1+|s|)(t-s)e^s,
\]
where $C_I$ is independent of sufficiently small $\xi$; this follows from the negative-tail estimate for $s\leq T$ and the just-established uniform bounds on the remaining finite interval. The majorant is integrable at $-\infty$, uniformly for $t$ in the chosen compact interval. Dominated convergence therefore shows that every such subsequential limit satisfies
\begin{equation}\label{eq:xi-seed-first-variation}
Z_\sigma^{\log}(t)=t+\sigma\int_{-\infty}^{t}(t-s)e^s
\cos V_{0,\sigma}(s)Z_\sigma^{\log}(s)\,\dd s.
\end{equation}
This linear Volterra equation has at most one solution with the growth bound
$O(1+|t|)$ on $(-\infty,T]$: on a sufficiently negative half-line its integral
operator is a contraction in the corresponding weighted supremum norm, and
uniqueness then extends to every finite interval by ordinary Volterra
uniqueness. Consequently all subsequential limits coincide with
$Z_\sigma^{\log}$, and the entire family converges locally uniformly to
$Z_\sigma^{\log}$.

The differentiated integral equation gives convergence of the first
derivatives on compact intervals. Differentiating it once more gives the
exact linear equation
\[
Q''_{\xi,\sigma}(t)=\sigma e^tA_{\xi,\sigma}(t)Q_{\xi,\sigma}(t).
\]
Since the outer-limit theorem gives $V_{\xi,\sigma}\to V_{0,\sigma}$ in
$C^\infty_{\mathrm{loc}}$, we also have
$A_{\xi,\sigma}\to\cos V_{0,\sigma}$ in $C^\infty_{\mathrm{loc}}$.
The displayed linear equation and its successive derivatives therefore
bootstrap the convergence of $Q_{\xi,\sigma}$ and its first derivative to
every fixed derivative. Therefore
\begin{equation}\label{eq:xi-seed-first-variation-Cm}
\frac{V_{\xi,\sigma}-V_{0,\sigma}}{\xi}
\longrightarrow Z_\sigma^{\log}
\quad\text{in }C^m(I)
\end{equation}
for every compact $I$ and every $m\geq0$.

To distinguish the logarithmic-time variable from the original seed
variable, define
\[
Z_\sigma^{\log}(t)=Z_\sigma^u(\sigma e^t),\qquad
u=\sigma e^t.
\]
Thus $Z_\sigma^u(u)=Z_\sigma^{\log}(\log|u|)$ on the side
$\operatorname{sgn}u=\sigma$. In the original variable it solves
\begin{equation}\label{eq:xi-Z-ode}
\bigl(u(Z_\sigma^u)'(u)\bigr)'
=\cos(Y_0(u))Z_\sigma^u(u),\qquad
Z_\sigma^u(u)-\log|u|\to0,\qquad
u(Z_\sigma^u)'(u)\to1
\quad(u\to0^\sigma).
\end{equation}
The Volterra equation gives the more precise endpoint estimates
\begin{equation}\label{eq:xi-Z-asymptotics}
\begin{aligned}
Z_\sigma^u(u)&=\log|u|
+O\!\left(|u|(1+|\log|u||)\right),\\
u(Z_\sigma^u)'(u)&=1
+O\!\left(|u|(1+|\log|u||)\right).
\end{aligned}
\end{equation}
In particular,
\[
(Z_\sigma^{\log})'(t)=u(Z_\sigma^u)'(u)\longrightarrow1,
\qquad
(Z_\sigma^u)'(u)=u^{-1}+O(1+|\log|u||).
\]
The logarithmic-time derivative is therefore bounded at the endpoint, whereas
the derivative in the original $u$-variable has the expected $u^{-1}$
singularity.

\subsection{The seed inner layer}

Fix $0<a_0<a_1<\infty$ and define
\[
W_{\xi,\sigma}(a)=V_{\xi,\sigma}(-a/\xi)
=Y_\xi(\sigma e^{-a/\xi}),\qquad a\in[a_0,a_1].
\]
The estimates \eqref{eq:xi-volterra-remainder} immediately imply
\begin{equation}\label{eq:xi-inner-seed}
	\begin{aligned}
		|W_{\xi,\sigma}(a)-(\omega_0-a)|&\leq e^{-a/\xi},\\
		|W'_{\xi,\sigma}(a)+1|&\leq \xi^{-1}e^{-a/\xi}.
	\end{aligned}
\end{equation}
The right-hand sides tend to zero uniformly on $[a_0,a_1]$. Hence
\[
W_{\xi,\sigma}\longrightarrow\omega_0-a
\quad\text{in }C^1([a_0,a_1]).
\]
This is an exponentially thin layer, since its $u$-scale is $|u|=e^{-a/\xi}$. Since $Y_0$ is continuous at zero, $Y_0(\sigma e^{-a/\xi})\to\omega_0$. Therefore, for every fixed $a>0$,
\begin{equation}\label{eq:xi-inner-nonuniform-seed}
	Y_\xi(\sigma e^{-a/\xi})-Y_0(\sigma e^{-a/\xi})
	\longrightarrow -a.
\end{equation}
This proves that convergence to the regular outer profile is not uniform in any punctured neighborhood of $u=0$. The logarithmic family converges to the regular branch away from the axes, but its exponentially thin inner layer prevents uniform convergence up to either axis.

\subsection{The linearized Gauss--Weingarten system}

We now transfer the seed limit to the exact normalized immersion. Fix $s_0>0$ once and for all, independently of $\xi$, and use the anchor $p_\sigma=(s_0,\sigma s_0)$ with the explicit, $\xi$-independent normalization \eqref{eq:frame-initial-data}. These data are a chosen rigid-motion gauge for the logarithmic family. For this analysis the exact Gauss--Weingarten system is continued from the anchor into the whole punctured quadrant
\[
Q_\sigma=\{(x,y):x>0,\ \sigma y>0\}.
\]
The displayed numerical domain \eqref{eq:truncated-domain} only shows the part $|xy|\geq s_0^2$; the inner-layer statements below concern the exact continuation into $0<|xy|<s_0^2$.

Write $F_\xi=(\e_{1,\xi},\e_{2,\xi},\nn_\xi)$ as a matrix with the frame vectors as columns, and put
\[
q_x=\begin{pmatrix}1\\0\\0\end{pmatrix},\qquad
q_y(\theta)=\begin{pmatrix}\cos\theta\\\sin\theta\\0\end{pmatrix}.
\]
For a scalar $\lambda$ and angle $\theta$, define
\begin{equation}\label{eq:xi-frame-matrices}
	A_x(\lambda)=
	\begin{pmatrix}0&\lambda&0\\-\lambda&0&-1\\0&1&0\end{pmatrix},\qquad
	A_y(\theta)=
	\begin{pmatrix}0&0&-\sin\theta\\0&0&\cos\theta\\
		\sin\theta&-\cos\theta&0\end{pmatrix}.
\end{equation}
Then the frame and position equations are
\begin{equation}\label{eq:xi-frame-position-matrix}
	(F_\xi)_x=F_\xi A_x((\omega_\xi)_x),\quad
	(F_\xi)_y=F_\xi A_y(\omega_\xi),\quad
	(r_\xi)_x=F_\xi q_x,\quad
	(r_\xi)_y=F_\xi q_y(\omega_\xi),
\end{equation}
where $\omega_\xi(x,y)=Y_\xi(xy)$. At the fixed anchor the data are independent of $\xi$ and are exactly those in \eqref{eq:frame-initial-data}. Let $F_{\mathrm{out}},r_{\mathrm{out}}$ denote the reconstruction of
$Y_0(xy)$ with those same anchor data, so that
$F_{\mathrm{out}}(p_\sigma)=F_\xi(p_\sigma)$ and
$r_{\mathrm{out}}(p_\sigma)=r_\xi(p_\sigma)$; put
\[
\omega_{\mathrm{out}}(x,y)=Y_0(xy),\qquad
\eta_\sigma(x,y)=Z_\sigma^u(xy).
\]
Define the parameter variations
\[
G_\sigma=\lim_{\xi\downarrow0}\frac{F_\xi-F_{\mathrm{out}}}{\xi},\qquad
h_\sigma=\lim_{\xi\downarrow0}\frac{r_\xi-r_{\mathrm{out}}}{\xi}.
\]
Differentiating \eqref{eq:xi-frame-position-matrix} at $\xi=0$ gives the complete linearized system
\begin{align}
	(G_\sigma)_x&=G_\sigma A_x((\omega_{\mathrm{out}})_x)
	+F_{\mathrm{out}}\begin{pmatrix}0&(\eta_\sigma)_x&0\\
		-(\eta_\sigma)_x&0&0\\0&0&0\end{pmatrix},
	\label{eq:xi-G-x}\\
	(G_\sigma)_y&=G_\sigma A_y(\omega_{\mathrm{out}})
	+F_{\mathrm{out}}\begin{pmatrix}
		0&0&-\eta_\sigma\cos\omega_{\mathrm{out}}\\
		0&0&-\eta_\sigma\sin\omega_{\mathrm{out}}\\
		\eta_\sigma\cos\omega_{\mathrm{out}}&\eta_\sigma\sin\omega_{\mathrm{out}}&0
	\end{pmatrix},\label{eq:xi-G-y}\\
	(h_\sigma)_x&=G_\sigma q_x,\label{eq:xi-h-x}\\
	(h_\sigma)_y&=G_\sigma q_y(\omega_{\mathrm{out}})
	+F_{\mathrm{out}}\eta_\sigma
	\begin{pmatrix}-\sin\omega_{\mathrm{out}}\\
		\cos\omega_{\mathrm{out}}\\0\end{pmatrix}.
	\label{eq:xi-h-y}
\end{align}
In these equations the y-connection is evaluated at the angle itself:
$A_y(\omega_{\mathrm{out}})$ and $q_y(\omega_{\mathrm{out}})$; only the x-connection depends on the derivative $\omega_x$. The forcing matrix in the x-frame equation is skew-symmetric, with entries $+(\eta_\sigma)_x$ and $-(\eta_\sigma)_x$ in positions $(1,2)$ and $(2,1)$, respectively. The definitions above are right derivatives because the parameter is restricted to $\xi\geq0$ and all limits are taken as $\xi\downarrow0$.
The initial conditions at $p_\sigma$ are
\begin{equation}\label{eq:xi-Gh-anchor}
	G_\sigma(p_\sigma)=0,\qquad h_\sigma(p_\sigma)=0.
\end{equation}
Since $\eta_{xy}=\cos(\omega_{\mathrm{out}})\eta$, this is the linearization of the flat Gauss--Weingarten system. On every compact subset of $Q_\sigma$ the coefficients and all their derivatives depend smoothly on $\xi$; ordinary smooth dependence for the compatible transport system therefore gives
\[
F_\xi=F_{\mathrm{out}}+\xi G_\sigma+o(\xi),\qquad
r_\xi=r_{\mathrm{out}}+\xi h_\sigma+o(\xi)
\quad\text{in }C^\infty_{\mathrm{loc}}(Q_\sigma).
\]
The behaviour of these variations at the axes must be treated separately.

\subsection{Inner layer adjacent to \texorpdfstring{$y=0$}{y=0}}

Let $K_x\subset(0,\infty)$ be compact and let $A=[a_0,a_1]\subset(0,\infty)$. Define
\begin{equation}\label{eq:xi-y-inner-curve}
	y_{\xi,\sigma}(x,a)=\frac{\sigma e^{-a/\xi}}{x}.
\end{equation}
Then, uniformly for $x\in K_x$ and $a\in A$,
\begin{align}
	\omega_\xi(x,y_{\xi,\sigma})&\longrightarrow\omega_0-a,
	\label{eq:xi-y-inner-angle}\\
	F_\xi(x,y_{\xi,\sigma})
	&=F_{\mathrm{out}}(x,0)+\xi G_\sigma(x,0)+o(\xi),
	\label{eq:xi-y-inner-frame}\\
	r_\xi(x,y_{\xi,\sigma})
	&=r_{\mathrm{out}}(x,0)+\xi h_\sigma(x,0)+o(\xi).
	\label{eq:xi-y-inner-position}
\end{align}
Here $G_\sigma(x,0)$ and $h_\sigma(x,0)$ are the continuous traces of the linearized fields from $\sigma y>0$. These traces exist. To see this, use \eqref{eq:xi-Z-asymptotics}: for $x$ in a compact subset of $(0,\infty)$,
\[
|\eta_\sigma(x,\sigma\rho)|\leq C(1+|\log\rho|),\qquad
|(\eta_\sigma)_x(x,\sigma\rho)|\leq C
\quad(0<\rho\leq\delta).
\]
The singular coefficient in the linearized $y$-equations is therefore integrable in $y$, and the $x$-equations have bounded forcing. Thus $G_\sigma$ and $h_\sigma$ have finite traces at $y=0$.

For the uniform expansion, first note from \eqref{eq:xi-outer-weighted} and its finite-interval continuation that
\[
|\omega_\xi(x,\sigma\rho)-\omega_{\mathrm{out}}(x,\sigma\rho)|
\leq C\xi(1+|\log\rho|).
\]
The right-hand side is integrable over $0<\rho\leq\delta$, uniformly for $x\in K_x$. Moreover, its quotient by $\xi$ converges in this $L^1$ norm to $\eta_\sigma(x,\sigma\rho)$: split the interval at a small fixed $\rho_0$, use compact $C^m$ convergence on $[\rho_0,\delta]$, and use the integrable logarithmic majorant on $(0,\rho_0)$. Since $A_y$ and $q_y$ are smooth with bounded derivatives, the corresponding coefficient difference quotients in \eqref{eq:xi-frame-position-matrix} converge in $L^1$. The variation-of-constants formula and Gronwall's inequality then give the first-order expansions uniformly for every endpoint $0\leq\rho\leq\delta$. This includes the moving endpoints \eqref{eq:xi-y-inner-curve} and proves \eqref{eq:xi-y-inner-frame}--\eqref{eq:xi-y-inner-position}.

The coordinate derivatives have a nontrivial inner profile. Along $y=0$, write
\[
F_{\mathrm{out}}(x,0)=
(\e_{1,\mathrm{out}}(x,0),\e_{2,\mathrm{out}}(x,0),
\nn_{\mathrm{out}}(x,0)).
\]
Since $r_x=\e_1$ and $r_y=\cos\omega\,\e_1+\sin\omega\,\e_2$,
\begin{equation}\label{eq:xi-y-inner-tangents}
	\begin{aligned}
		(r_\xi)_x(x,y_{\xi,\sigma})&\longrightarrow\e_{1,\mathrm{out}}(x,0),\\
		(r_\xi)_y(x,y_{\xi,\sigma})&\longrightarrow
		\cos(\omega_0-a)\e_{1,\mathrm{out}}(x,0)
		+\sin(\omega_0-a)\e_{2,\mathrm{out}}(x,0).
	\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{eq:xi-y-no-C1}
	\lim_{\xi\downarrow0}
	\left\|(r_\xi)_y(x,y_{\xi,\sigma})-(r_{\mathrm{out}})_y(x,0)\right\|
	=2\left|\sin\frac a2\right|.
\end{equation}
Thus the position and frame have a uniform first-order limit at this side, but the immersion does not converge in $C^1$ up to $y=0$.

\subsection{Inner layer adjacent to \texorpdfstring{$x=0$}{x=0}}

The other axis is different in the chosen frame gauge. Fix a compact set $K_y$ contained in $\{y:\sigma y>0\}$ and again let $a\in A$. Put
\begin{equation}\label{eq:xi-x-inner-curve}
	x_{\xi,\sigma}(y,a)=\frac{e^{-a/\xi}}{|y|}.
\end{equation}
For $s=\log x$ and $t=s+\log|y|$, one has $\omega_x=V'_{\xi,\sigma}(t)/x$. The $x$-connection in \eqref{eq:xi-frame-position-matrix} becomes
\begin{equation}\label{eq:xi-x-log-frame}
	\frac{\dd F_\xi}{\dd s}=F_\xi
	\begin{pmatrix}
		0&V'_{\xi,\sigma}(t)&0\\
		-V'_{\xi,\sigma}(t)&0&-x\\
		0&x&0
	\end{pmatrix}.
\end{equation}
Let
\[
J=\begin{pmatrix}0&1&0\\-1&0&0\\0&0&0\end{pmatrix},\qquad
H=\begin{pmatrix}0&0&0\\0&0&-1\\0&1&0\end{pmatrix}.
\]
Along the inner curve, $a=-\xi t$ and \eqref{eq:xi-volterra-remainder} gives
\[
\frac{V'_{\xi,\sigma}(-a/\xi)}{\xi}\to1,
\qquad \frac{x_{\xi,\sigma}(y,a)}{\xi}\to0,
\]
uniformly for $a\in A$ and $y\in K_y$. Hence the inner frame equation is
\[
\frac{\dd F}{\dd a}=-FJ,
\]
whose solution matched to the zero-slope outer-limit frame is
$F_{\mathrm{out}}(0,y)\exp(-aJ)$, where
\[
\exp(-aJ)=\begin{pmatrix}\cos a&-\sin a&0\\
	\sin a&\cos a&0\\0&0&1\end{pmatrix}.
\]
The matching is justified by first starting at a fixed $x_*>0$, using outer convergence there, integrating to the inner point, and then letting $x_*\downarrow0$: the nonconstant remainder in $V'_{\xi,\sigma}$ has integral at most $x_*|y|$ in $s$, and the $xH$ term has integral at most $x_*$. Both errors vanish uniformly on compact $K_y$ as $x_*\downarrow0$.

Consequently, uniformly for $y\in K_y$ and $a\in A$,
\begin{align}
	F_\xi(x_{\xi,\sigma},y)&\longrightarrow
	F_{\mathrm{out}}(0,y)\exp(-aJ),\label{eq:xi-x-inner-frame}\\
	(r_\xi)_x(x_{\xi,\sigma},y)&\longrightarrow
	F_{\mathrm{out}}(0,y)\begin{pmatrix}\cos a\\\sin a\\0\end{pmatrix},
	\label{eq:xi-x-inner-rx}\\
	(r_\xi)_y(x_{\xi,\sigma},y)&\longrightarrow
	F_{\mathrm{out}}(0,y)q_y(\omega_0).
	\label{eq:xi-x-inner-ry}
\end{align}
The normal vector is unchanged in this limit, because $\exp(-aJ)$ fixes the third coordinate. In particular, the frame itself has a finite rotation profile and does not converge uniformly to $F_{\mathrm{out}}(0,y)$ near $x=0$.

The position nevertheless has a regular first-order limit:
\begin{equation}\label{eq:xi-x-inner-position}
	r_\xi(x_{\xi,\sigma}(y,a),y)
	=r_{\mathrm{out}}(0,y)+\xi h_\sigma(0,y)+o(\xi),
\end{equation}
where $h_\sigma(0,y)$ is the finite trace of the position variation. Indeed, in the logarithmic coordinate $s=\log x$ the linearized frame equation has forcing $(Z_\sigma^{\log})'(t)J=u(Z_\sigma^u)'(u)J$, where $t=s+\log|y|$ and $u=xy$. By \eqref{eq:xi-Z-asymptotics}, its scalar coefficient tends to $1$ as $s\to-\infty$ and is therefore bounded, so the linearized frame satisfies $G_\sigma(x,y)=O(1+|\log x|)$, uniformly for $y$ in a compact subset of the chosen half-line. Since $(h_\sigma)_x=G_\sigma q_x$, the variation $h_\sigma$ has a finite trace at $x=0$.

We give the corresponding nonlinear estimate explicitly. Fix such a compact set $K_y$ and choose $x_*>0$ so small that $t=\log(x|y|)$ lies in the weighted-estimate range whenever $0<x\leq x_*$ and $y\in K_y$. From \eqref{eq:xi-outer-weighted} and the derivative estimate immediately following it, together with the finite-interval continuous-dependence estimate, one obtains
\[
\left|V'_{\xi,\sigma}(t)-V'_{0,\sigma}(t)\right|
\leq C_{K_y}\xi,
\qquad t=\log(x|y|),\quad 0<x\leq x_*.
\]
Indeed, on the weighted half-line the difference is bounded by $\xi+C\xi e^t(2+|t|)$, and $e^t(2+|t|)$ is bounded there; the remaining finite interval is covered by \eqref{eq:xi-outer-Cm}. In the $s=\log x$ coordinate the two frame equations have the same $xH$ term, and their skew-symmetric connection matrices differ only by $(V'_{\xi,\sigma}-V'_{0,\sigma})J$. Variation of constants, using orthogonality of both frames, and the $O(\xi)$ difference at the fixed point $x=x_*$, therefore gives
\[
\|F_\xi(x,y)-F_{\mathrm{out}}(x,y)\|
\leq C_{K_y}\min\{1,\xi(1+|\log x|)\},
\qquad 0<x\leq x_*,\quad y\in K_y.
\]
The constant may depend on $x_*$ and $K_y$, but not on $x$, $a$, or small $\xi$. In particular,
\[
\frac{\|F_\xi(x,y)-F_{\mathrm{out}}(x,y)\|}{\xi}
\leq C_{K_y}(1+|\log x|),
\]
and the right-hand side is integrable on $(0,x_*)$.

To pass from this estimate to the position, write the trace at the axis using
$r_x=Fq_x$:
\[
r_\xi(0,y)=r_\xi(x_*,y)
-\int_0^{x_*}F_\xi(x,y)q_x\,\dd x.
\]
For every fixed $x>0$, compact smooth dependence gives $(F_\xi-F_{\mathrm{out}})/\xi\to G_\sigma$ and $(r_\xi(x_*,y)-r_{\mathrm{out}}(x_*,y))/\xi\to h_\sigma(x_*,y)$. The integrable majorant just proved permits dominated convergence in the
integral, uniformly for $y\in K_y$; hence
\[
r_\xi(0,y)=r_{\mathrm{out}}(0,y)+\xi h_\sigma(0,y)+o(\xi).
\]
Finally, $x_{\xi,\sigma}(y,a)\leq e^{-a_0/\xi}/\min_{y\in K_y}|y|$, so the remaining segment from $0$ to $x_{\xi,\sigma}$ changes the position by at most $x_{\xi,\sigma}=o(\xi)$, since $\|F_\xi q_x\|=1$. This proves \eqref{eq:xi-x-inner-position}, uniformly for $a\in A$ and $y\in K_y$.

At this axis the non-uniform derivative is the other coordinate derivative:
\begin{equation}\label{eq:xi-x-no-C1}
	\lim_{\xi\downarrow0}
	\left\|(r_\xi)_x(x_{\xi,\sigma}(y,a),y)-(r_{\mathrm{out}})_x(0,y)\right\|
	=2\left|\sin\frac a2\right|.
\end{equation}
Thus neither side admits $C^1$ convergence all the way to its singular axis. The two inner profiles are complementary: near $y=0$ the frame is unchanged at leading order and $r_y$ rotates in its tangent plane; near $x=0$ the frame rotates by $\exp(-aJ)$ and this rotation compensates the change in $r_y$, while $r_x$ carries the inner profile. At either inner layer, the coefficientwise limits of the first fundamental form in the original $(x,y)$ coordinates and of the frame-based mixed coefficient are
\begin{equation}\label{eq:xi-inner-forms}
	I_{\mathrm{in}}^{\mathrm{coeff}}=\dd x^2+2\cos(\omega_0-a)\,\dd x\,\dd y+\dd y^2,
	q_{\mathrm{in}}^{\mathrm{coeff}}=2\sin(\omega_0-a).
\end{equation}
These are limits of the original-coordinate coefficients evaluated at moving points; they are not, in general, the fundamental forms of a limiting inner immersion. To see the distinction, define the inner rescaled position maps
\[
\mathcal R_{\xi,\sigma}^{(y)}(x,a)
=r_\xi\!\left(x,\frac{\sigma e^{-a/\xi}}{x}\right),
\qquad
\mathcal R_{\xi,\sigma}^{(x)}(y,a)
=r_\xi\!\left(\frac{e^{-a/\xi}}{|y|},y\right).
\]
The position limits \eqref{eq:xi-y-inner-position} and \eqref{eq:xi-x-inner-position} imply, locally uniformly on the compact sets under consideration,
\[
\mathcal R_{\xi,\sigma}^{(y)}(x,a)\longrightarrow r_{\mathrm{out}}(x,0),
\qquad
\mathcal R_{\xi,\sigma}^{(x)}(y,a)\longrightarrow r_{\mathrm{out}}(0,y).
\]
Both limits are independent of $a$. Their derivatives in the layer variable therefore vanish, so each limiting map from $(x,a)$ or $(y,a)$ has rank at most one. In particular, neither is a regular two-dimensional inner immersion, even when $\sin(\omega_0-a)\ne0$.

The moving-point limits of the original-coordinate tangent vectors, given by \eqref{eq:xi-y-inner-tangents} and \eqref{eq:xi-x-inner-rx}--\eqref{eq:xi-x-inner-ry}, can nevertheless form a nondegenerate pair when $\sin(\omega_0-a)\ne0$. They are limits of $((r_\xi)_x,(r_\xi)_y)$, not the derivatives of the collapsed inner position maps with respect to their rescaled variables. Accordingly, $I_{\mathrm{in}}^{\mathrm{coeff}}$ and $q_{\mathrm{in}}^{\mathrm{coeff}}$ are coefficient limits only; $q_{\mathrm{in}}^{\mathrm{coeff}}\,\dd x\,\dd y$ is not the classical second fundamental form of either collapsed inner map, and no Gaussian curvature is assigned to those maps. The algebraic quotient of the limiting coefficient determinants is $-1$ wherever $\sin(\omega_0-a)\ne0$, as inherited from the finite-$\xi$ Gauss--Weingarten identities, but it is not the Gaussian curvature of a limiting inner immersion. For each fixed $\xi>0$, the exact finite-parameter reconstruction has $K=-1$ wherever it is regular; the outer-limit reconstruction also has $K=-1$ on its own regular set. At inner levels $\omega_0-a\in\pi\mathbb Z$, the coefficientwise limiting tangent pair is degenerate, while the corresponding finite-$\xi$ point need not be degenerate.

\subsection{Numerical cross-check and scope of the computation}

The preceding statements are analytic results. As an independent and reproducible numerical cross-check, the seed Volterra problem, its first variation, and the nonlinear and linearized frame/position systems were integrated with an adaptive DOP853 solver. The complete Python source and the instructions needed to reproduce the runs are given in Appendix~\ref{app:l04-python-verification}. The computation uses the asymptotic start $t_S=-250$ and leading-order initial data there. The quantity $e^{-250}$ bounds the omitted Volterra tail in the seed initial data at that starting point; it is not a bound for the total error after numerical propagation of the seed, frame, and position systems.

The test parameters were $\omega_0=1$, $a=0.7$, $s_0=0.5$, and the comparison paths used $x_0=1$ near $y=0$ and $|y_0|=0.1$ near $x=0$. The four values $\xi=0.1,0.05,0.025,0.0125$ and both signs $\sigma=\pm1$ were tested. The DOP853 settings were $\texttt{rtol}=2\cdot10^{-12}$, $\texttt{atol}=2\cdot10^{-14}$, with seed maximum step $0.2$; the transport maximum steps were $0.025$ in actual $y$ and $0.15$ in each logarithmic coordinate. The primary matrix norm below is the Frobenius norm and the primary vector norm is the Euclidean norm. Each table entry is the maximum over the two signs. Thus the table gives a worst-sign envelope at each $\xi$; it does not display the separate $(\xi,\sigma)$ values or by itself establish the observed rate for each fixed sign.

For clarity, let
\[
 y_{\xi,\sigma}=\frac{\sigma e^{-a/\xi}}{x_0},\qquad
 x_{\xi,\sigma}=\frac{e^{-a/\xi}}{|y_0|}.
\]
The four errors computed in the test are
\[
\begin{aligned}
 E_{F,y}(\xi,\sigma)
 &=\left\|\frac{F_\xi(x_0,y_{\xi,\sigma})-F_{\rm out}(x_0,0)}{\xi}
       -G_\sigma(x_0,0)\right\|_F,\\
 E_{r,y}(\xi,\sigma)
 &=\left\|\frac{r_\xi(x_0,y_{\xi,\sigma})-r_{\rm out}(x_0,0)}{\xi}
       -h_\sigma(x_0,0)\right\|_2,\\
 E_{F,x}(\xi,\sigma)
 &=\left\|F_\xi(x_{\xi,\sigma},y_0)
       -F_{\rm out}(0,y_0)\exp(-aJ)\right\|_F,\\
 E_{r,x}(\xi,\sigma)
 &=\left\|\frac{r_\xi(x_{\xi,\sigma},y_0)-r_{\rm out}(0,y_0)}{\xi}
       -h_\sigma(0,y_0)\right\|_2.
\end{aligned}
\]
The axis traces in this finite computation are approximated by continuing the regular and linearized systems to $\log|y|=-80$ or $\log x=-80$, respectively; the residual outer-axis tails are not separately extrapolated. Thus the entries are reproducible numerical diagnostics for the stated finite procedure, rather than certified exact-axis errors.

The independently recomputed values, rounded to four significant digits, are
\[
\begin{array}{c|cccc}
 \xi&E_{F,y}&E_{r,y}&E_{F,x}&E_{r,x}\\ \hline
 0.1    &2.482\cdot10^{-1}&1.937\cdot10^{-1}&5.043\cdot10^{-1}&2.616\cdot10^{-1}\\
 0.05   &1.215\cdot10^{-1}&9.507\cdot10^{-2}&2.487\cdot10^{-1}&9.143\cdot10^{-2}\\
 0.025  &6.061\cdot10^{-2}&4.758\cdot10^{-2}&1.233\cdot10^{-1}&4.513\cdot10^{-2}\\
 0.0125 &3.026\cdot10^{-2}&2.379\cdot10^{-2}&6.134\cdot10^{-2}&2.242\cdot10^{-2}
\end{array}
\]
All four columns decrease as $\xi$ is halved, but the ratios are not uniformly close to two at every step. In the first three columns the successive ratios are approximately $2.00$--$2.04$. In the fourth column, $E_{r,x}$, the first ratio is $0.2616/0.09143\approx2.86$, while the next two are approximately $2.03$ and $2.01$. The table is therefore consistent with first-order decay at the smaller values of $\xi$, but its first $E_{r,x}$ step should not be described as a factor-of-two reduction.

The seed first variation was checked independently by comparing $(V_{\xi,\sigma}-V_{0,\sigma})/\xi$ with $Z_\sigma^{\log}$ at $t\in\{-10,-5,-2,\log(1/4)\}$. The maximum discrepancies over these sample points and both signs were
\[
\begin{array}{c|cccc}
 \xi&0.1&0.05&0.025&0.0125\\ \hline
 \max\left|(V_{\xi,\sigma}-V_{0,\sigma})/\xi-Z_\sigma^{\log}\right|
 &1.437\cdot10^{-1}&7.619\cdot10^{-2}&3.901\cdot10^{-2}&1.971\cdot10^{-2}
\end{array}
\]
This is a finite-$\xi$ first-order remainder, not a solver residual; its approximately linear decrease with $\xi$ is consistent with convergence to the seed first variation.

Further structural checks gave a maximum two-path discrepancy of $6.26\cdot10^{-13}$ among the frame, position, and variation data at the same regular point. The maximum orthonormality defect $\|F^{\mathsf T}F-I\|_F$ was $1.32\cdot10^{-14}$, and the maximum determinant defect $|\det F-1|$ was $9.33\cdot10^{-15}$. The baseline run reproduces the four-column error table to the displayed precision, verifies both signs, and tests path compatibility and frame constraints to numerical precision.

The interactive HTML file is supplied as a visualization of the truncated reconstruction. It is not executed by the Python verification script, and no numerical validation of its browser-internal states is claimed here. The DOP853 outputs below are independent numerical checks of the seed, first variation, and continuous Gauss--Weingarten/position systems; they do not depend on Chromium or on an export/merge workflow.

To separate the finite-start error from the ODE integration error, the Python-only
verification propagates the first omitted Volterra-tail term from $T=-36$.
Put $\theta=\omega_0+\xi T$ and $P=uY'(u)$. The leading omitted terms at $T$ are
\[
\begin{aligned}
\delta V(T)&=\sigma e^T
\frac{(1-\xi^2)\sin\theta-2\xi\cos\theta}{(1+\xi^2)^2},\\
\delta P(T)&=\sigma e^T
\frac{\sin\theta-\xi\cos\theta}{1+\xi^2}.
\end{aligned}
\]
For the zero-slope profile these reduce to
$\delta V_0(T)=\delta P_0(T)=\sigma e^T\sin\omega_0$.
The correction differences are propagated directly as small variables, avoiding
subtraction of nearly equal values of $P$. The residual in the initial Volterra
expansion is of order $e^{2T}$ for fixed case parameters. The maximum leading-
versus-corrected discrepancies over both signs are:
\[
\begin{array}{c|c|c|c|c}
\log u_{\min}&\max|\Delta P|&\max|\Delta Y'|&
\max|\Delta P_0|&\max|\Delta Y_0'|\\ \hline
-6  &1.056\cdot10^{-16}&4.262\cdot10^{-14}&2.030\cdot10^{-16}&8.190\cdot10^{-14}\\
-16 &9.871\cdot10^{-17}&8.771\cdot10^{-10}&1.952\cdot10^{-16}&1.734\cdot10^{-9}\\
-36 &1.222\cdot10^{-16}&5.269\cdot10^{-1}&1.952\cdot10^{-16}&8.415\cdot10^{-1}
\end{array}
\]
Here $\Delta P$ is the difference in $uY'$, while
$\Delta Y'=\Delta P/u_{\min}$. At the smallest cutoff an
$O(e^{-36})$ logarithmic-derivative tail can therefore correspond to an
order-one ordinary-derivative discrepancy. These quantities must not be
conflated. Row-by-row values for all seven cases and both signs are provided in
\texttt{finite\_start\_seed\_accuracy.csv}.

The DOP853 reconstruction checks use the finite start $t_S=-250$. For the
reported inner samples $a=0.7$ and $\xi\geq0.0125$, the moving points have
$t=-a/\xi\geq-56$, so they lie inside that integration interval. This verifies
only those finitely many parameter values. A fixed finite $t_S$ does not give a
uniform approximation as $\xi\downarrow0$: the omitted initial Volterra tail
is $O(e^{t_S})$, and its contribution relative to an $O(\xi)$ first-variation
scale is not uniformly small when $e^{t_S}/\xi$ is allowed to grow. To compute
an inner interval $a\in[a_0,a_1]$ by forward integration, the start must satisfy
$t_S\leq-a_1/\xi$; to make the startup error negligible on the first-variation
scale one also requires $e^{t_S}=o(\xi)$. The exact inner-layer theorem is for
the exact asymptotic family, not for a fixed-start numerical surrogate.

The HTML visualization has the more restrictive fixed seed start $t_S=-36$
and admits only $|xy|\geq e^{-36}$. It can display an inner point only when
$a/\xi\leq36$. It therefore does not resolve the inner limit as
$\xi\downarrow0$; its role is visualization on the stated truncated domain.

The HTML seed evaluator starts at $t_S=-36$. For products genuinely below $u_0=e^{-36}$ it returns the frozen surrogate values $Y=\omega_0$ and $Y'=0$. To absorb floating-point round-off in the product $xy$ at the boundary, values within $16$ machine epsilons of $u_0$ are clamped to $u_0$ and evaluated from the first Taylor segment. In the distributed interface, the logarithmic-branch cutoff is constrained by the slider to
\[
u_{\min}=e^\lambda,\qquad -36\leq\lambda\leq-6,
\]
and the geometric reconstruction is carried out only on the part of the domain with $|xy|\geq u_{\min}$. Hence every node admitted to the displayed logarithmic branch is in the Taylor-covered region; genuinely sub-cutoff nodes are not admitted to the reconstructed branch and are excluded by its validity mask.

The cutoff still restricts the inner layer. A point on the inner scale $|xy|=e^{-a/\xi}$ is included only if $u_{\min}\leq e^{-a/\xi}$, equivalently $a/\xi\leq-\log u_{\min}\leq36$. Thus the interface cannot display inner points with $a/\xi>36$, and may exclude additional inner points when the selected $u_{\min}$ is larger than $e^{-36}$. This is a restriction of the displayed computational window, not a defect in the exact logarithmic seed. The numerical cross-check in this subsection used an independent solver with a much more negative starting point; it does not validate the browser visualization outside the cutoff region or remove this finite-window restriction.

The HTML reconstruction uses adaptive RK4 step-doubling for its regular-reference anchor, boundary-hyperbola sweep, and column transports. These local acceptance checks are implementation safeguards, not rigorous global error estimates. The HTML file is a separate visualization; the reproducible numerical cross-check described here is the independent DOP853 computation and does not execute or certify the browser implementation.

\section{Conclusion}

For every fixed $\omega_0\in\mathbb R$, the exact logarithmic seed problem has a unique zero-slope outer profile $Y_0$. The Volterra estimates prove
\[
Y_\xi\longrightarrow Y_0
\quad\text{in }C^\infty_{\mathrm{loc}}((0,\infty))
\text{ and }C^\infty_{\mathrm{loc}}(( -\infty,0)).
\]
The profile extends smoothly through $u=0$ by the integral identity \eqref{eq:xi-outer-u-derivative}, and satisfies $Y_0(0)=\omega_0$, $Y_0'(0)=\sin\omega_0$. No condition $\omega_0\in\pi\mathbb Z$ is imposed. When $\sin\omega_0\ne0$, this outer-limit seed is nonconstant.

With the same fixed anchor data in each sign sector, the corresponding Gauss--Weingarten frames and position maps converge in $C^\infty_{\mathrm{loc}}$ on every punctured quadrant to the reconstruction of $\omega_{\mathrm{out}}(x,y)=Y_0(xy)$. Its first fundamental form is
\[
I_0=dx^2+2\cos Y_0(xy)\,dx\,dy+dy^2,
\qquad \det I_0=\sin^2Y_0(xy),
\]
and its frame-based mixed coefficient is $q_0(xy)=2\sin Y_0(xy)$, which agrees with the classical mixed coefficient of the second fundamental form wherever the limiting map is regular. Thus the limiting map is an immersion precisely where $\sin Y_0(xy)\ne0$; it is rank-deficient on the level set $Y_0(xy)\in\pi\mathbb Z$. In particular, rank one is not a universal property of the outer limit. Its one-sided axis metric trace has determinant $\sin^2\omega_0$.

The convergence is nevertheless a singular perturbation: on the inner scale $|xy|=e^{-a/\xi}$ the angle tends to $\omega_0-a$, rather than to the outer axis value $\omega_0$. The inner metric and frame-based mixed-coefficient limits are therefore generally different from their outer traces. The resulting failure of uniform convergence near both coordinate axes is compatible with local smooth convergence on every compact subset of each punctured quadrant. The frame and position profiles on the two inner axes are given in
\eqref{eq:xi-y-inner-frame}--\eqref{eq:xi-y-inner-tangents} and
\eqref{eq:xi-x-inner-frame}--\eqref{eq:xi-x-inner-position}. The inner coefficient limits are limits of the original-coordinate coefficients at moving points; the corresponding inner rescaled position maps collapse in the layer variable and do not define regular inner immersions or classical inner second fundamental forms.

The outer profile is the unique regular scalar Goursat profile with constant axial data $\omega_0$. Under the cited atlas constant-data identification in Section~\ref{sec:regular-branch-identification}, it is the regular Amsler--Goursat scalar profile. After matching the fixed anchor gauges by the $\xi$-independent rigid motions constructed there, the Gauss--Weingarten frames and position maps converge locally smoothly on every punctured quadrant to the corresponding regular Goursat reconstruction. This reconstructed map is an immersion precisely where $\sin Y_0(xy)\ne0$ and is rank-deficient on $Y_0(xy)\in\pi\mathbb Z$; in particular, for $\omega_0\in\pi\mathbb Z$ the zero-slope profile is constant and the reconstruction is rank one. This identification uses the full regular scalar initial-value problem and the uniqueness of the Gauss--Weingarten reconstruction; it does not rely on an assumed vanishing of the frame-based mixed coefficient on the axes. Its axis trace is $2\sin\omega_0$, and the limiting metric determinant there is $\sin^2\omega_0$.

For every fixed $\xi>0$, by contrast, the logarithmic seed is singular and is not defined on the axes. Its convergence to the regular branch is therefore nonuniform up to either axis, as quantified by the seed, frame, and tangent inner profiles above. The independently anchored sign sectors may differ by fixed rigid motions; no single common Euclidean placement for the full positive-$\xi$ family across the excluded axes is asserted. Numerical computations check selected estimates but do not replace the analytic proofs.

\section*{Declarations}
\textbf{Funding.} The author declares that no funds, grants, or other support were received during the preparation of this manuscript.

\textbf{Competing interests.} The author has no relevant financial or non-financial interests to disclose.

\section*{ORCID}

Anton Y. Kalmykov (\href{https://orcid.org/0009-0001-7185-4367}{ORCID: 0009-0001-7185-4367})

\appendix
\section{The interactive demonstration}

The self-contained interactive demonstration is included in the companion source bundle as the file \texttt{Amsler surface logarithmic branch demo.html}. The version bundled here is the symmetry-reconstruction implementation used for the regular-reference
anchor described above.

\begin{figure}[ht]
	\centering
	\IfFileExists{screenshot_logarithmic_demonstration.png}{
		\includegraphics[width=\textwidth]{screenshot_logarithmic_demonstration.png}
	}{\fbox{\parbox{0.9\textwidth}{\centering The demonstration screenshot is not included in this source bundle.}}}
	\caption{An interactive, browser-based demonstration of the Amsler surface reconstruction for the logarithmic branch. 
	}
\end{figure}

\subsection{Reproducible Python verification of the numerical cross-check}
\label{app:l04-python-verification}

The compact companion script \texttt{verify\_amsler\_log.py} reproduces the
DOP853 tables in the numerical cross-check. It requires Python~3, NumPy, and
SciPy only. It does not import, launch, or test a browser; the HTML file is a
separate visualization.

Run the script from the directory containing it:
\begin{verbatim}
python verify_amsler_log.py --outdir log_results
\end{verbatim}

The script writes \texttt{near\_y\_zero\_errors\_by\_sign.csv} for the test
with $y\to0$ at fixed $x=1$, and
\texttt{near\_x\_zero\_errors\_by\_sign.csv} for the test with
$x\to0$ at fixed $|y|=0.1$. These filenames refer to the coordinate tending
to zero, not to the geometric name of the corresponding axis. It also writes
the path-independence table, the seed first-variation table, the finite-start
tail diagnostic, a JSON summary, and a text report. The script checks only
the finite numerical parameter set stated above. The source file is distributed
next to the PDF and LaTeX source in the companion package.

\begin{verbatim}
#!/usr/bin/env python3
"""Compact DOP853 checks for the Amsler logarithmic branch.

Requires Python 3, NumPy, and SciPy. Checks the stated finite-parameter
seed, first-variation, frame, and position computations. The exact
singular-limit results remain analytical. No browser code is included.
"""
from __future__ import annotations

import argparse
import csv
import hashlib
import json
import math
import platform
import sys
from dataclasses import dataclass
from pathlib import Path
from typing import Dict, Iterable, Tuple

import numpy as np
import scipy
from scipy.integrate import solve_ivp


# Numerical test parameters used in the manuscript.
OMEGA0 = 1.0
A_INNER = 0.7
S0 = 0.5
FIXED_ABS_Y_NEAR_X_ZERO = 0.1
FIXED_X_NEAR_Y_ZERO = 1.0
XIS = (0.1, 0.05, 0.025, 0.0125)
SIGMAS = (+1, -1)
T_START_DEFAULT = -250.0

# Matrices for the x- and y-connections in the logarithmic coordinates.
J = np.array([[0.0, 1.0, 0.0], [-1.0, 0.0, 0.0], [0.0, 0.0, 0.0]])
H = np.array([[0.0, 0.0, 0.0], [0.0, 0.0, -1.0], [0.0, 1.0, 0.0]])
QX = np.array([1.0, 0.0, 0.0])


def ay(theta: float) -> np.ndarray:
    s, c = math.sin(theta), math.cos(theta)
    return np.array([[0.0, 0.0, -s], [0.0, 0.0, c], [s, -c, 0.0]])


def qy(theta: float) -> np.ndarray:
    return np.array([math.cos(theta), math.sin(theta), 0.0])


def day_dtheta_times(eta: float, theta: float) -> np.ndarray:
    s, c = math.sin(theta), math.cos(theta)
    return eta * np.array([[0.0, 0.0, -c], [0.0, 0.0, -s], [c, s, 0.0]])


def dqy_dtheta_times(eta: float, theta: float) -> np.ndarray:
    return eta * np.array([-math.sin(theta), math.cos(theta), 0.0])


@dataclass
class SolverConfig:
    rtol: float = 2.0e-12
    atol: float = 2.0e-14
    max_step: float = 0.2


class SeedBundle:
    """Dense DOP853 solutions for V_xi, V_0, and Z_sigma."""

    def __init__(self, sigma: int, xi: float, t_start: float,
                 t_end: float, cfg: SolverConfig, omega0: float = OMEGA0):
        self.sigma = int(sigma)
        self.xi = float(xi)
        self.omega0 = float(omega0)
        self.t_start = float(t_start)
        self.t_end = float(t_end)
        self.cfg = cfg

        def rhs(t: float, w: np.ndarray) -> np.ndarray:
            vx, px, v0, p0, z, zp = w
            fac = self.sigma * math.exp(t)
            return np.array([
                px,
                fac * math.sin(vx),
                p0,
                fac * math.sin(v0),
                zp,
                fac * math.cos(v0) * z,
            ])

        w0 = np.array([
            self.omega0 + self.xi * self.t_start,
            self.xi,
            self.omega0,
            0.0,
            self.t_start,
            1.0,
        ])
        self.sol = solve_ivp(
            rhs, (self.t_start, self.t_end), w0, method="DOP853",
            rtol=cfg.rtol, atol=cfg.atol, max_step=cfg.max_step,
            dense_output=True,
        )
        if not self.sol.success:
            raise RuntimeError(f"seed solve failed: {self.sol.message}")

    def eval(self, t: float) -> Tuple[float, float, float, float, float, float]:
        if t < self.t_start - 1e-12 or t > self.t_end + 1e-12:
            raise ValueError(f"seed requested outside [{self.t_start}, {self.t_end}]: {t}")
        w = self.sol.sol(float(t))
        return tuple(float(v) for v in w)


TAIL_CASES = (
    (1.0, 0.1, 8.0, 6.0), (1.0, 0.1, 8.0, 16.0),
    (1.0, 0.1, 8.0, 36.0), (0.0, 0.1, 8.0, 36.0),
    (2.3, 1.0, 16.0, 6.0), (1.0, 10.0, 8.0, 6.0),
    (0.0, 10.0, 8.0, 36.0),
)

def run_finite_start_seed_accuracy(out: Path, cfg: SolverConfig) -> Dict[str, float]:
    """Propagate the first omitted Volterra-tail term from tS=-36.

    For theta=omega0+xi*T, the leading omitted terms at T are
      delta V = sigma*exp(T)*Im(exp(i*theta)/(1+i*xi)^2),
      delta P = sigma*exp(T)*Im(exp(i*theta)/(1+i*xi)), P=uY'(u).
    The zero-slope terms are their xi=0 specialization. We propagate the
    differences directly as small variables, using a trigonometric difference
    identity to avoid subtracting nearly equal sine values. This reports the
    finite-start tail separately in V, P=uY', and Y'=P/u.
    """
    rows = []
    T = -36.0
    rtol = min(cfg.rtol, 2.0e-13)
    max_step = min(cfg.max_step, 0.1)
    # Small delta variables need a much smaller absolute tolerance than the
    # O(1) base solution; the sine difference is evaluated stably below.
    atol = np.array([2e-15, 2e-15, 2e-15, 2e-15,
                     1e-30, 1e-30, 1e-30, 1e-30], dtype=float)

    for omega0, xi, length, minus_log_umin in TAIL_CASES:
        u_min = math.exp(-minus_log_umin)
        t_boundary = math.log(u_min)
        for sign in (-1, 1):
            theta = omega0 + xi * T
            eT = math.exp(T)
            den = 1.0 + xi * xi
            corr_v = sign * eT * ((1.0 - xi * xi) * math.sin(theta) -
                                  2.0 * xi * math.cos(theta)) / (den * den)
            corr_p = sign * eT * (math.sin(theta) - xi * math.cos(theta)) / den
            zero_corr_v = sign * eT * math.sin(omega0)
            zero_corr_p = sign * eT * math.sin(omega0)

            # State=(V,P,V0,P0,dV,dP,dV0,dP0); d-variables are propagated
            # directly so that small O(e^-36) differences are not lost when
            # subtracting two O(1) double-precision trajectories.
            initial = np.array([
                omega0 + xi * T, xi, omega0, 0.0,
                corr_v, corr_p, zero_corr_v, zero_corr_p,
            ], dtype=float)

            def rhs(t: float, w: np.ndarray) -> np.ndarray:
                fac = sign * math.exp(t)
                v, p, v0, p0, dv, dp, dv0, dp0 = w
                nonlinear_delta_sine = 2.0 * math.cos(v + 0.5 * dv) * math.sin(0.5 * dv)
                regular_delta_sine = 2.0 * math.cos(v0 + 0.5 * dv0) * math.sin(0.5 * dv0)
                return np.array([
                    p, fac * math.sin(v),
                    p0, fac * math.sin(v0),
                    dp, fac * nonlinear_delta_sine,
                    dp0, fac * regular_delta_sine,
                ], dtype=float)

            if t_boundary == T:
                final = initial
                nfev = 0
            else:
                sol = solve_ivp(
                    rhs, (T, t_boundary), initial, method="DOP853",
                    rtol=rtol, atol=atol, max_step=max_step,
                )
                if not sol.success:
                    raise RuntimeError(f"Finite-start tail-difference solve failed: {sol.message}")
                final = sol.y[:, -1]
                nfev = int(sol.nfev)

            dv, dp, dv0, dp0 = map(float, final[4:8])
            rows.append({
                "omega0": omega0, "xi": xi, "L": length,
                "log_u_min": -minus_log_umin, "u_min": u_min,
                "sigma": sign, "t_boundary": t_boundary,
                "finite_leading_start": T, "tail_corrected_start": T,
                "nonlinear_tail_correction_V_at_start": corr_v,
                "nonlinear_tail_correction_uYprime_at_start": corr_p,
                "zero_slope_tail_correction_V_at_start": zero_corr_v,
                "zero_slope_tail_correction_uYprime_at_start": zero_corr_p,
                "finite_vs_tail_corrected_angle_abs_difference": abs(dv),
                "finite_vs_tail_corrected_uYprime_abs_difference": abs(dp),
                "finite_vs_tail_corrected_dYdu_abs_difference": abs(dp) / u_min,
                "finite_vs_tail_corrected_zero_slope_angle_abs_difference": abs(dv0),
                "finite_vs_tail_corrected_zero_slope_uYprime_abs_difference": abs(dp0),
                "finite_vs_tail_corrected_zero_slope_dYdu_abs_difference": abs(dp0) / u_min,
                "tail_difference_solver_nfev": nfev,
                "tail_difference_solver_rtol": rtol,
                "tail_difference_solver_atol_delta": 1e-30,
                "tail_difference_solver_max_step": max_step,
                "first_tail_correction_remainder_order_at_tS": "O(exp(2*tS)) for fixed case parameters",
            })

    write_csv(out / "finite_start_seed_accuracy.csv", rows)
    maxima = {
        "nonlinear_angle": max(r["finite_vs_tail_corrected_angle_abs_difference"] for r in rows),
        "nonlinear_uYprime": max(r["finite_vs_tail_corrected_uYprime_abs_difference"] for r in rows),
        "nonlinear_dYdu": max(r["finite_vs_tail_corrected_dYdu_abs_difference"] for r in rows),
        "zero_slope_angle": max(r["finite_vs_tail_corrected_zero_slope_angle_abs_difference"] for r in rows),
        "zero_slope_uYprime": max(r["finite_vs_tail_corrected_zero_slope_uYprime_abs_difference"] for r in rows),
        "zero_slope_dYdu": max(r["finite_vs_tail_corrected_zero_slope_dYdu_abs_difference"] for r in rows),
    }
    details = {
        "comparison": "leading asymptotic t=-36 versus first Volterra-tail-corrected t=-36, propagated as a difference system to each cutoff",
        "rows": len(rows),
        "maxima": maxima,
        "interpretation": (
            "The boundary seed discrepancy against a DOP853 solve started at t=-36 measures numerical implementation relative to the same finite-start problem. "
            "The present table measures the leading omitted Volterra tail using the first asymptotic correction, propagated in a stable difference system. "
            "Both P=uY' and Y'=P/u are shown. At u_min=e^-36, an O(e^-36) difference in P can yield an O(1) difference in Y'. "
            "The first tail correction leaves an O(e^(2*tS)) initial remainder for fixed case parameters; propagated differences are empirical numerical diagnostics, not rigorous global error bounds."
        ),
    }
    (out / "finite_start_seed_accuracy_summary.json").write_text(
        json.dumps(details, indent=2), encoding="utf-8"
    )
    return maxima



def initial_state(sigma: int) -> np.ndarray:
    F = np.diag([1.0, float(sigma), float(sigma)])
    z = np.zeros(3)
    return np.concatenate([F.ravel(), z, F.ravel(), z, np.zeros(9), z])


def unpack_state(w: np.ndarray):
    i = 0
    Fxi = w[i:i+9].reshape(3, 3); i += 9
    rxi = w[i:i+3]; i += 3
    F0 = w[i:i+9].reshape(3, 3); i += 9
    r0 = w[i:i+3]; i += 3
    G = w[i:i+9].reshape(3, 3); i += 9
    h = w[i:i+3]
    return Fxi, rxi, F0, r0, G, h


def pack_derivative(Fxi_d, rxi_d, F0_d, r0_d, G_d, h_d) -> np.ndarray:
    return np.concatenate([
        Fxi_d.ravel(), rxi_d,
        F0_d.ravel(), r0_d,
        G_d.ravel(), h_d,
    ])


def integrate_y_actual(state: np.ndarray, x: float, y0: float, y1: float,
                       seed: SeedBundle, cfg: SolverConfig) -> np.ndarray:
    """Transport along y at fixed x, parameterized by actual y."""
    if y0 == y1:
        return state.copy()

    def rhs(y: float, w: np.ndarray) -> np.ndarray:
        if y == 0.0:
            raise FloatingPointError("actual-y integration reached y=0")
        vx, _, v0, _, z, _ = seed.eval(math.log(abs(x * y)))
        Fxi, _, F0, _, G, _ = unpack_state(w)
        Axi, A0 = ay(vx), ay(v0)
        qxi, q0 = qy(vx), qy(v0)
        B0 = day_dtheta_times(z, v0)
        dq0 = dqy_dtheta_times(z, v0)
        return pack_derivative(
            Fxi @ Axi, Fxi @ qxi,
            F0 @ A0, F0 @ q0,
            G @ A0 + F0 @ B0,
            G @ q0 + F0 @ dq0,
        )

    sol = solve_ivp(rhs, (y0, y1), state, method="DOP853",
                    rtol=cfg.rtol, atol=cfg.atol, max_step=0.025)
    if not sol.success:
        raise RuntimeError(f"y-transport failed: {sol.message}")
    return sol.y[:, -1]


def integrate_y_log(state: np.ndarray, x: float, sigma: int, z0: float, z1: float,
                    seed: SeedBundle, cfg: SolverConfig) -> np.ndarray:
    """Transport in y at fixed x using z=log|y|, so y=sigma*exp(z)."""
    if z0 == z1:
        return state.copy()

    def rhs(z: float, w: np.ndarray) -> np.ndarray:
        y = float(sigma) * math.exp(z)
        vx, _, v0, _, zz, _ = seed.eval(math.log(x) + z)
        Fxi, _, F0, _, G, _ = unpack_state(w)
        Axi, A0 = ay(vx), ay(v0)
        qxi, q0 = qy(vx), qy(v0)
        B0 = day_dtheta_times(zz, v0)
        dq0 = dqy_dtheta_times(zz, v0)
        return y * pack_derivative(
            Fxi @ Axi, Fxi @ qxi,
            F0 @ A0, F0 @ q0,
            G @ A0 + F0 @ B0,
            G @ q0 + F0 @ dq0,
        )

    sol = solve_ivp(rhs, (z0, z1), state, method="DOP853",
                    rtol=cfg.rtol, atol=cfg.atol, max_step=0.15)
    if not sol.success:
        raise RuntimeError(f"log-y transport failed: {sol.message}")
    return sol.y[:, -1]


def integrate_x_log(state: np.ndarray, y: float, s0: float, s1: float,
                    seed: SeedBundle, cfg: SolverConfig) -> np.ndarray:
    """Transport in x at fixed y using s=log(x)."""
    if s0 == s1:
        return state.copy()
    logy = math.log(abs(y))

    def rhs(s: float, w: np.ndarray) -> np.ndarray:
        x = math.exp(s)
        _, pxi, _, p0, _, zp = seed.eval(s + logy)
        Fxi, _, F0, _, G, _ = unpack_state(w)
        Mxi = pxi * J + x * H
        M0 = p0 * J + x * H
        return pack_derivative(
            Fxi @ Mxi, x * (Fxi @ QX),
            F0 @ M0, x * (F0 @ QX),
            G @ M0 + F0 @ (zp * J),
            x * (G @ QX),
        )

    sol = solve_ivp(rhs, (s0, s1), state, method="DOP853",
                    rtol=cfg.rtol, atol=cfg.atol, max_step=0.15)
    if not sol.success:
        raise RuntimeError(f"log-x transport failed: {sol.message}")
    return sol.y[:, -1]



def integrate_y_log_regular_trace(state: np.ndarray, x: float, sigma: int, z0: float, z1: float,
                                  seed: SeedBundle, cfg: SolverConfig) -> np.ndarray:
    """Continue only (F0,r0,G,h) to the y-axis trace; freeze finite-xi fields."""
    if z0 == z1:
        return state.copy()

    def rhs(z: float, w: np.ndarray) -> np.ndarray:
        y = float(sigma) * math.exp(z)
        _, _, v0, _, zz, _ = seed.eval(math.log(x) + z)
        _, _, F0, _, G, _ = unpack_state(w)
        A0, q0 = ay(v0), qy(v0)
        return pack_derivative(
            np.zeros((3, 3)), np.zeros(3),
            y * (F0 @ A0), y * (F0 @ q0),
            y * (G @ A0 + F0 @ day_dtheta_times(zz, v0)),
            y * (G @ q0 + F0 @ dqy_dtheta_times(zz, v0)),
        )

    sol = solve_ivp(rhs, (z0, z1), state, method="DOP853",
                    rtol=cfg.rtol, atol=cfg.atol, max_step=0.15)
    if not sol.success:
        raise RuntimeError(f"regular log-y trace failed: {sol.message}")
    return sol.y[:, -1]


def integrate_x_log_regular_trace(state: np.ndarray, y: float, s0: float, s1: float,
                                  seed: SeedBundle, cfg: SolverConfig) -> np.ndarray:
    """Continue only (F0,r0,G,h) to the x-axis trace; freeze finite-xi fields."""
    if s0 == s1:
        return state.copy()
    logy = math.log(abs(y))

    def rhs(s: float, w: np.ndarray) -> np.ndarray:
        x = math.exp(s)
        _, _, _, p0, _, zp = seed.eval(s + logy)
        _, _, F0, _, G, _ = unpack_state(w)
        M0 = p0 * J + x * H
        return pack_derivative(
            np.zeros((3, 3)), np.zeros(3),
            F0 @ M0, x * (F0 @ QX),
            G @ M0 + F0 @ (zp * J),
            x * (G @ QX),
        )

    sol = solve_ivp(rhs, (s0, s1), state, method="DOP853",
                    rtol=cfg.rtol, atol=cfg.atol, max_step=0.15)
    if not sol.success:
        raise RuntimeError(f"regular log-x trace failed: {sol.message}")
    return sol.y[:, -1]

def frobenius_norm(a: np.ndarray) -> float:
    return float(np.linalg.norm(a.ravel()))


def max_norm(a: np.ndarray) -> float:
    return float(np.max(np.abs(a)))


def orthogonality_defect(F: np.ndarray) -> float:
    return frobenius_norm(F.T @ F - np.eye(3))


def run_near_y_zero(xi: float, sigma: int, seed: SeedBundle, cfg: SolverConfig) -> Dict[str, float]:
    """Inner layer as y tends to zero (the x-axis), with x fixed at 1."""
    st = initial_state(sigma)
    # p_sigma=(s0,sigma*s0) -> (s0,sigma*s0/2) -> (1,sigma*s0^2/2s0)
    # With s0=0.5, the intermediate y is sigma*0.25.
    st = integrate_y_actual(st, S0, sigma*S0, sigma*0.25, seed, cfg)
    st = integrate_x_log(st, sigma*0.25, math.log(S0), math.log(FIXED_X_NEAR_Y_ZERO), seed, cfg)
    z_end = -A_INNER / xi
    st = integrate_y_log(st, FIXED_X_NEAR_Y_ZERO, sigma, math.log(0.25), z_end, seed, cfg)
    Fxi, rxi, _, _, _, _ = unpack_state(st)
    # The theorem compares with traces at y=0, not with outer fields evaluated
    # at the moving endpoint. Continue only the regular/linearized fields to z=-80.
    trace = integrate_y_log_regular_trace(st, FIXED_X_NEAR_Y_ZERO, sigma, z_end, -80.0, seed, cfg)
    _, _, F0, r0, G, h = unpack_state(trace)

    EFy_f = frobenius_norm((Fxi - F0) / xi - G)
    Ery_2 = float(np.linalg.norm((rxi - r0) / xi - h))
    EFy_m = max_norm((Fxi - F0) / xi - G)
    Ery_m = max_norm((rxi - r0) / xi - h)
    return {
        "xi": xi, "sigma": sigma,
        "E_F_y_fro": EFy_f, "E_r_y_euclid": Ery_2,
        "E_F_y_max": EFy_m, "E_r_y_max": Ery_m,
        "ortho_Fxi": orthogonality_defect(Fxi),
        "ortho_F0": orthogonality_defect(F0),
        "det_Fxi_minus_1": abs(float(np.linalg.det(Fxi)) - 1.0),
        "det_F0_minus_1": abs(float(np.linalg.det(F0)) - 1.0),
        "seed_inner_angle_error": abs(seed.eval(z_end)[0] - (OMEGA0 - A_INNER)),
        "inner_log_endpoint": z_end,
    }


def run_near_x_zero(xi: float, sigma: int, seed: SeedBundle, cfg: SolverConfig) -> Dict[str, float]:
    """Inner layer as x tends to zero (the y-axis), with |y| fixed at 0.1."""
    st = initial_state(sigma)
    st = integrate_y_actual(st, S0, sigma*S0, sigma*FIXED_ABS_Y_NEAR_X_ZERO, seed, cfg)
    s_end = -A_INNER / xi - math.log(FIXED_ABS_Y_NEAR_X_ZERO)
    st = integrate_x_log(st, sigma*FIXED_ABS_Y_NEAR_X_ZERO, math.log(S0), s_end, seed, cfg)
    Fxi, rxi, _, _, _, _ = unpack_state(st)
    # Compare against the actual x=0 traces, not the regular fields at x_inner.
    trace = integrate_x_log_regular_trace(st, sigma*FIXED_ABS_Y_NEAR_X_ZERO, s_end, -80.0, seed, cfg)
    _, _, F0, r0, G, h = unpack_state(trace)
    rot = np.array([[math.cos(A_INNER), -math.sin(A_INNER), 0.0],
                    [math.sin(A_INNER), math.cos(A_INNER), 0.0],
                    [0.0, 0.0, 1.0]])
    EFx_f = frobenius_norm(Fxi - F0 @ rot)
    Erx_2 = float(np.linalg.norm((rxi - r0) / xi - h))
    EFx_m = max_norm(Fxi - F0 @ rot)
    Erx_m = max_norm((rxi - r0) / xi - h)
    return {
        "xi": xi, "sigma": sigma,
        "E_F_x_fro": EFx_f, "E_r_x_euclid": Erx_2,
        "E_F_x_max": EFx_m, "E_r_x_max": Erx_m,
        "ortho_Fxi": orthogonality_defect(Fxi),
        "ortho_F0": orthogonality_defect(F0),
        "det_Fxi_minus_1": abs(float(np.linalg.det(Fxi)) - 1.0),
        "det_F0_minus_1": abs(float(np.linalg.det(F0)) - 1.0),
        "seed_inner_angle_error": abs(seed.eval(-A_INNER/xi)[0] - (OMEGA0 - A_INNER)),
        "log_x_endpoint": s_end,
        "log_u_endpoint": -A_INNER / xi,
    }


def run_path_check(xi: float, sigma: int, seed: SeedBundle, cfg: SolverConfig) -> Dict[str, float]:
    """Compare two coordinate paths to the same regular point (1, sigma*0.25)."""
    # Path A: y first, then x.
    a = initial_state(sigma)
    a = integrate_y_actual(a, S0, sigma*S0, sigma*0.25, seed, cfg)
    a = integrate_x_log(a, sigma*0.25, math.log(S0), 0.0, seed, cfg)

    # Path B: x first, then y.
    b = initial_state(sigma)
    b = integrate_x_log(b, sigma*S0, math.log(S0), 0.0, seed, cfg)
    b = integrate_y_actual(b, 1.0, sigma*S0, sigma*0.25, seed, cfg)

    Fa, ra, F0a, r0a, Ga, ha = unpack_state(a)
    Fb, rb, F0b, r0b, Gb, hb = unpack_state(b)
    return {
        "xi": xi, "sigma": sigma,
        "path_Fxi_fro": frobenius_norm(Fa-Fb),
        "path_rxi_euclid": float(np.linalg.norm(ra-rb)),
        "path_F0_fro": frobenius_norm(F0a-F0b),
        "path_r0_euclid": float(np.linalg.norm(r0a-r0b)),
        "path_G_fro": frobenius_norm(Ga-Gb),
        "path_h_euclid": float(np.linalg.norm(ha-hb)),
    }


def run_seed_variation(xi: float, sigma: int, seed: SeedBundle) -> Dict[str, float]:
    ts = [-10.0, -5.0, -2.0, math.log(0.25)]
    vals = []
    for t in ts:
        vx, _, v0, _, z, _ = seed.eval(t)
        vals.append(abs((vx-v0)/xi-z))
    return {"xi": xi, "sigma": sigma, "seed_quotient_Z_max": max(vals),
            "seed_quotient_Z_at_log025": vals[-1]}


def write_csv(path: Path, rows: Iterable[Dict[str, float]]) -> None:
    rows = list(rows)
    if not rows:
        return
    keys = list(rows[0].keys())
    with path.open("w", newline="", encoding="utf-8") as f:
        w = csv.DictWriter(f, fieldnames=keys)
        w.writeheader()
        w.writerows(rows)


def aggregate_max(rows: Iterable[Dict[str, float]], keys: Iterable[str]) -> Dict[str, float]:
    rows = list(rows)
    return {k: max(float(r[k]) for r in rows) for k in keys}


def read_csv_rows(path: Path) -> list[Dict[str, str]]:
    with path.open("r", newline="", encoding="utf-8") as f:
        return list(csv.DictReader(f))



def main() -> int:
    parser = argparse.ArgumentParser(description=__doc__)
    parser.add_argument("--outdir", default="log_results")
    args = parser.parse_args()

    out = Path(args.outdir)
    out.mkdir(parents=True, exist_ok=True)
    cfg = SolverConfig()
    t_end = math.log(0.5) + 0.1

    y_rows, x_rows, path_rows, seed_rows = [], [], [], []
    for sigma in SIGMAS:
        for xi in XIS:
            seed = SeedBundle(sigma, xi, T_START_DEFAULT, t_end, cfg)
            # The tested moving inner points all lie to the right of t=-250.
            if -A_INNER / xi < T_START_DEFAULT:
                raise RuntimeError("The fixed numerical start does not reach the requested inner point")
            y_rows.append(run_near_y_zero(xi, sigma, seed, cfg))
            x_rows.append(run_near_x_zero(xi, sigma, seed, cfg))
            path_rows.append(run_path_check(xi, sigma, seed, cfg))
            seed_rows.append(run_seed_variation(xi, sigma, seed))

    write_csv(out / "near_y_zero_errors_by_sign.csv", y_rows)
    write_csv(out / "near_x_zero_errors_by_sign.csv", x_rows)
    write_csv(out / "path_independence.csv", path_rows)
    write_csv(out / "seed_first_variation.csv", seed_rows)

    y_max = aggregate_max(y_rows, ["E_F_y_fro", "E_r_y_euclid", "E_F_y_max", "E_r_y_max"])
    x_max = aggregate_max(x_rows, ["E_F_x_fro", "E_r_x_euclid", "E_F_x_max", "E_r_x_max"])
    orth_keys = ["ortho_Fxi", "ortho_F0", "det_Fxi_minus_1", "det_F0_minus_1"]
    y_orth = aggregate_max(y_rows, orth_keys)
    x_orth = aggregate_max(x_rows, orth_keys)
    seed_max = max(r["seed_quotient_Z_max"] for r in seed_rows)
    finite_start_max = run_finite_start_seed_accuracy(out, cfg)
    path_max = aggregate_max(
        path_rows,
        ["path_Fxi_fro", "path_rxi_euclid", "path_F0_fro", "path_r0_euclid",
         "path_G_fro", "path_h_euclid"],
    )

    summary = {
        "title": "DOP853 cross-check for the Amsler logarithmic branch",
        "script_sha256": hashlib.sha256(Path(__file__).read_bytes()).hexdigest(),
        "parameters": {
            "omega0": OMEGA0, "a": A_INNER, "s0": S0,
            "fixed_x_for_layer_near_y_zero": FIXED_X_NEAR_Y_ZERO,
            "fixed_abs_y_for_layer_near_x_zero": FIXED_ABS_Y_NEAR_X_ZERO,
            "xis": list(XIS), "sigmas": list(SIGMAS),
            "t_start": T_START_DEFAULT, "t_end": t_end,
            "method": "DOP853", "rtol": cfg.rtol, "atol": cfg.atol,
            "max_step_seed": cfg.max_step,
            "transport_max_steps": {"actual_y": 0.025, "log_y": 0.15, "log_x": 0.15},
        },
        "norm_convention": {
            "matrix": "Frobenius norm; max-entry norm is secondary",
            "vector": "Euclidean norm; max-entry norm is secondary",
        },
        "max_over_xi_and_sigma": {
            "near_y_zero": y_max, "near_x_zero": x_max,
            "near_y_zero_orthogonality_and_determinant": y_orth,
            "near_x_zero_orthogonality_and_determinant": x_orth,
            "seed_first_variation_quotient_Z_max": float(seed_max),
        },
        "max_path_independence_defects": path_max,
        "finite_start_seed_accuracy": finite_start_max,
        "runtime": {
            "python": sys.version, "platform": platform.platform(),
            "numpy": np.__version__, "scipy": scipy.__version__,
        },
        "scope": [
            "Only the stated finite parameter set is checked numerically.",
            "The exact outer and inner limits are proved analytically and are not inferred from these finite computations.",
            "The finite-start comparison at t=-36 is a separate diagnostic for the browser seed cutoff, not a validation of the exact inner limit.",
            "No browser, Chromium, Playwright, HTML export, or browser-port test is executed by this script.",
            "All numerical differences are diagnostics, not rigorous global error bounds.",
        ],
    }
    (out / "summary.json").write_text(json.dumps(summary, indent=2), encoding="utf-8")

    lines = [
        "Numerical verification report",
        "",
        "DOP853 seed, first-variation, frame, and position checks.",
        "No browser or Chromium execution is performed.",
        "",
        f"Parameters: omega0={OMEGA0}, a={A_INNER}, s0={S0}, xi={XIS}, sigma={SIGMAS}",
        f"Seed start: t={T_START_DEFAULT}; rtol={cfg.rtol:g}; atol={cfg.atol:g}; max_step={cfg.max_step:g}",
        "",
        "| xi | near y=0: max E_F | near y=0: max E_r | near x=0: max E_F | near x=0: max E_r |",
        "|---:|---:|---:|---:|---:|",
    ]
    for xi in XIS:
        yr = [r for r in y_rows if r["xi"] == xi]
        xr = [r for r in x_rows if r["xi"] == xi]
        lines.append(
            f"| {xi:g} | {max(r['E_F_y_fro'] for r in yr):.6e} | "
            f"{max(r['E_r_y_euclid'] for r in yr):.6e} | "
            f"{max(r['E_F_x_fro'] for r in xr):.6e} | "
            f"{max(r['E_r_x_euclid'] for r in xr):.6e} |"
        )
    lines += [
        "", "Structural checks",
        f"- Maximum two-path frame/position/variation discrepancy: {max(path_max.values()):.3e}.",
        f"- Maximum near-y=0 run orthogonality defect: {max(y_orth['ortho_Fxi'], y_orth['ortho_F0']):.3e}.",
        f"- Maximum near-x=0 run orthogonality defect: {max(x_orth['ortho_Fxi'], x_orth['ortho_F0']):.3e}.",
        f"- Maximum near-y=0 run determinant defect: {max(y_orth['det_Fxi_minus_1'], y_orth['det_F0_minus_1']):.3e}.",
        f"- Maximum near-x=0 run determinant defect: {max(x_orth['det_Fxi_minus_1'], x_orth['det_F0_minus_1']):.3e}.",
        f"- Maximum sampled first-variation quotient discrepancy: {seed_max:.3e}.",
        "", "Finite-start diagnostic at t=-36 (separate from DOP853 tolerance)",
        f"- Maximum nonlinear angle difference: {finite_start_max['nonlinear_angle']:.6e}.",
        f"- Maximum nonlinear difference in P=uY': {finite_start_max['nonlinear_uYprime']:.6e}.",
        f"- Maximum nonlinear difference in Y'=P/u: {finite_start_max['nonlinear_dYdu']:.6e}.",
        f"- Maximum zero-slope difference in Y': {finite_start_max['zero_slope_dYdu']:.6e}.",
        "These tail-correction values quantify the omitted leading asymptotic term at the fixed start; they are not a rigorous propagated error bound.",
        "", "Interpretation",
        "The exact singular-limit statements are analytic. The script checks only the displayed finite parameter set.",
        "The fixed-start numerical family is not asserted to converge uniformly in the moving inner limit as xi tends to zero.",
    ]
    (out / "report.txt").write_text("\n".join(lines) + "\n", encoding="utf-8")
    print(json.dumps({
        "output_dir": str(out.resolve()),
        "near_y_zero_max": y_max,
        "near_x_zero_max": x_max,
        "max_path_defect": path_max,
        "finite_start_seed_accuracy": finite_start_max,
    }, indent=2))
    return 0


if __name__ == "__main__":
    raise SystemExit(main())
\end{verbatim}

\end{document}